\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=142mm,textheight=216mm,centering,headheight=16pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,array,enumitem}
\usepackage{microtype,fancyhdr,xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{hyperref}
\definecolor{ink}{RGB}{23,54,86}
\definecolor{sea}{RGB}{0,100,91}
\definecolor{tint}{RGB}{224,242,239}
\hypersetup{pdftitle={Counting accepting paths on smooth quartics in centred integer boxes},pdfauthor={},pdfsubject={Counting complexity and Diophantine equations},pdfcreator={LaTeX},colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea}
\setlist{leftmargin=1.9em,itemsep=3pt,topsep=5pt}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\sh}{\#\mathsf P}

\newcommand{\R}{\mathbb R}
\newcommand{\A}{\mathbb A}
\newcommand{\up}{\mathsf{UP}}
\newcommand{\np}{\mathsf{NP}}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}

\newcommand{\bits}{\ell}
\newcommand{\acc}{\operatorname{acc}}
\newcommand{\lo}{\preccurlyeq}
\newcommand{\lc}{\operatorname{lcm}}

\newcommand{\hx}[1]{\href{https://hexagonmath.org/#1v1}{Hexagon #1v1}}
\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink} Counting accepting paths on smooth\\[4pt] quartics in centred integer boxes\par}
\end{center}
\begin{abstract}
For each polynomial-time nondeterministic machine there is one fixed integer polynomial of total degree four whose zeros count its accepting computations on the original binary input. All unknowns range over the same centred interval of integers, with a strict dyadic bound of polynomial bit length. The quartic is smooth over the input line over the integers. Its geometric fibres are integral and rational. It has a section over every ring of $p$-adic integers. The count is exact even for machines with just one accepting computation.

The main step enforces a one-sided inequality without adding multiplicity. Two consecutive terms of a Pell recurrence place a linear test less than one step from a face of the box. To certify the length before using the test we select four-square representations inside an auxiliary computation. We give a proof of the required natural-number counting theorem and separate the use of the box from the geometric argument.

A second realization counts normalized rank-one matrices in a sparse integral tensor pencil with a supplied optimal decomposition. With individual bounds in each factor the counts multiply under grouped tensor products.
\end{abstract}

\section{Introduction}\label{intro}

Counting solutions makes a familiar way of representing inequalities problematic. An integer $a$ is nonnegative precisely when it is a sum of four squares. Replacing the condition $a\ge0$ by this equation gives eight solutions at $a=1$, while it gives only one at $a=0$. A construction that uses several such conditions can alter the relative weights of its solutions. Even a question about uniqueness is sensitive to this change.

We consider a bound on solutions specified by the binary length of the input. We use the bound itself to impose a chosen direction on a variable. The method keeps the equation fixed as the length changes. In particular the equation has no argument for the radius of the box.

\subsection{Counting in the original parameter}

Let $\N=\{0,1,\ldots\}$, write $\bits(0)=1$ and let $\bits(x)=1+\floor{\log_2 x}$ for $x>0$. A natural number is presented in binary, with the one-letter word $0$ for zero and without leading zeroes otherwise. For a nondeterministic machine $M$ let $\acc_M(x)$ denote the number of accepting computations. Identical effects of distinct transitions do not identify paths. A polynomial time bound on every branch is understood.

For a polynomial $q$ with positive integral values on positive integers put
\[
  R_q(x)=2^{q(\bits(x))}-1,\qquad
  B_q^h(x)=\{z\in\Z^h : \max_i|z_i|\le R_q(x)\}.
\]
A polynomial bit bound in this paper means a bound specified by such a fixed $q$ with integer coefficients. Its degree can depend on the machine. For $G\in\Z[x,z_1,\ldots,z_h]$ write
\[
 c_{G,q}(x)=\#\{z\in B_q^h(x):G(x,z)=0\}.
\]

\begin{theorem}[Signed quartic counts]\label{main}
For every polynomial-time nondeterministic machine $M$ there are $h$, $q$ and $G$ as above, with $G$ of total degree four, such that
\begin{equation}\label{countidentity}
                        c_{G,q}(x)=\acc_M(x)\qquad(x\in\N).
\end{equation}
There is a bijection under which the computation can be recovered from the bounded point in deterministic polynomial time. The polynomial $q$ can be taken of the form $(n+A)^{3b}$ with positive integers $A,b$.

The hypersurface $G=0$ is smooth over $\A^1_{\Z}$ under projection to $x$. All its geometric fibres are integral and rational. Over $\Z[1/2]$ it has a polynomial section, and over $\Z_2$ it has a constant section in the auxiliary coordinates. Consequently each fibre over an integer has a point over $\R$ and over every $\Z_p$. Conversely all the functions $c_{G,q}$ belong to $\sh$, even if one drops the smoothness and degree requirements.
\end{theorem}

We use $\sh$ in the accepting-path convention of Valiant \cite{Valiant}. Thus the theorem characterizes the functions in this class on numerical inputs. Arbitrary finite binary strings can first be coded by prefixing a $1$. For the numerical convention in the theorem the input appearing in $G$ is exactly $x$. Packing extra information into a different input will only be an intermediate operation.

\begin{corollary}\label{up}
A set $L\subseteq\N$ belongs to $\up$ precisely when it is the support of a count as in Theorem~\ref{main} taking values in $\{0,1\}$. A bound of $k$ on the number of accepting paths, for any fixed $k$, or a polynomial bound on that number, is preserved in both directions.
\end{corollary}
\begin{proof}
Apply \eqref{countidentity} in one direction. In the other, guess each coordinate by its offset from the lower end of the interval in exactly $q(\bits(x))+1$ bits. Reject the one unused code. Each point is guessed once and the equation can be checked in polynomial time.
\end{proof}

In particular the word \emph{bounded} in the theorem is consequential. Neither the corollary nor the theorem restricts solutions with even one coordinate outside $B_q^h(x)$. Questions about global single-fold Diophantine representations remain open.

\subsection{Related problems}

Adleman and Manders studied representations of computation by fixed polynomials with short witnesses \cite{AM,MA}. Bitwise inclusion of one natural number in another has an important role in Diophantine simulation of computation, going back to Jones and Matiyasevich \cite{JM}. Yu \cite{Yu} gives a fixed verifier for this operation on native binary inputs. Existence of witnesses is different from preservation of their number.

The direct starting point here is Ganz \cite[Theorem 3.6]{Box}. It gives the accepting-path count with auxiliary variables in a box of \emph{natural numbers}. The signed polynomial-height question is posed there in Remark~3.18. We give a detailed proof of the natural-number result below to specify exactly which bound, which inputs and which witness multiplicities are available. The proof of that part follows the method in \cite[Sections 3.1--3.6]{Box}, with larger estimates and a different choice of the sizes of the congruence moduli. We make no claim to the natural-number theorem.

The global setting is represented by the classical work on exponential Diophantine definitions and Diophantine representations \cite{DPR,Mat,DMR,JM}. Even a single global uniqueness assertion for the right exponential graph would have far-reaching consequences. A box supplied externally is a resource. The proof here gives explicit examples of where we use that resource. Another distinction concerns the shape of the family. The smooth quartic construction in \cite[Section 3]{Smooth} provides a method of retaining integral conditions while improving the geometry. We modify the homogenizing coordinate so that only one sign survives and every auxiliary variable is forced.

For an application to linear spaces of matrices we use the sparse presentation of \cite[Sections 5--6]{Pencil}. We include its construction and a proof for grouped products. The question concerns the number of normalized rank-one matrices, with a complete optimal tensor decomposition available at the outset.

\subsection{Two different uniqueness arguments}

Suppose for a moment that the input length $n$ were already available in the equations. Take
\[
 s=(n+A)^b,\qquad L=2^s,\qquad J=s^2,\qquad R=L^J-1 .
\]
The polynomial bound $q=s^3$ gives exactly $R_q(x)=R$. We will force two consecutive terms $V,T$ of a recurrence, with
\[
                   0\le R-T<V,\qquad VL\le R+1 .
\]
For a quantity $v$ that should be nonnegative introduce the coordinate $u=Vv-T$. If $v\le-1$ then $u<-R$. If $0\le v\le L/2$ then $|u|\le R$. There is only one possible $u$.

But $n$ is itself normally inferred from inequalities. To obtain $n$ before using this test, we first allow several square representations. The signs and the choice of a particular representation will be checked after the interval test becomes available. A preliminary machine on a packed integer checks these choices with one successful computation. We need no deterministic method of finding the selected representations of large composite integers.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\fill[tint] (0,-.38) rectangle (7.7,.38);
\draw[thick,ink,->] (-2.0,0)--(9.2,0);
\foreach \x/\txt in {0/{-R},7.7/{R}}{
\draw[thick] (\x,-.43)--(\x,.43);
\node[below] at (\x,-.43) {$\txt$};}
\foreach \x/\v in {-1.3/{-T-V},.62/{-T},2.54/{-T+V},4.46/{-T+2V}} {
\filldraw[sea] (\x,0) circle (2pt);
\node[above] at (\x,.42) {$\v$};}
\draw[<->,ink] (.62,-.45)--(2.54,-.45) node[midway,below] {$V$};
\end{tikzpicture}
\caption{The interval test at the negative face. The first point allowed by the input bound corresponds to $v=0$. The horizontal distances are schematic.}\label{face}
\end{figure}

Sections~\ref{signedpart}--\ref{geometry} give the signed construction assuming the natural-box result stated in Section~\ref{signedpart}. Sections~\ref{naturalstart}--\ref{tableau} prove that result. A reader interested only in the change of signs can use the natural-box statement directly. We then derive consequences for count predicates and for integral tensors.

\tableofcontents
\section{From paths to a test on a packed integer}\label{signedpart}

We will use the following theorem with a machine constructed in this section. Its proof later in the paper uses no signed-box representation. Throughout, a fixed representation can depend on a machine and on a chosen polynomial clock for it.

\begin{theorem}[Natural boxes, cf.\ {\cite[Theorem 3.6]{Box}}]\label{Nbox}
Given a polynomial-time nondeterministic machine $N$, there are an integer polynomial $F(z,w_1,\ldots,w_a)$ and a polynomial $p$ with integer coefficients and positive values on the positive integers such that
\[
 \acc_N(z)=\#\{w\in\N^a:F(z,w)=0,\quad w_i<2^{p(\bits(z))}\}.
\]
There are deterministic polynomial-time inverse bijections between the two witness sets for each $z$.
\end{theorem}

This statement refers to the coordinates of the displayed polynomial, including any introduced while building it. Replacing a prescribed box by a larger one on the strength of an asymptotic upper bound on the intended witnesses could introduce new solutions. We therefore use precisely the exponent $p$ furnished by the theorem.

\subsection{A choice with a unique accepting branch}

Put $S(a)=\sum_{i=1}^4 a_i^2$ for a four-tuple. We use a particular selector for Lagrange's four-square theorem.

\begin{lemma}\label{selector}
There is a function $\rho:\N\to\N^4$ with $S(\rho(v))=v$ and a polynomial-time nondeterministic machine which on input $(v,a)$ has exactly one accepting path if $a=\rho(v)$, and none otherwise.
\end{lemma}

\begin{proof}
For $v=0,1$ take $(v,0,0,0)$. For $v>1$ we use the theorem of Bumby \cite{Bumby} on four squares for a prime, in the form recorded by Pollack and Trevi\~no \cite[Section 5]{PT}. For primes a fixed deterministic polynomial-time procedure produces a representation, and quaternion multiplication gives one for a number presented by a list of its prime factors. Use one fixed such procedure, list factors with repetition in nondecreasing order, and multiply from left to right. For clarity, in scalar and vector coordinates the multiplication law is
\[
 (a,u)(b,v)=(ab-u\cdot v,\,av+bu+u\times v).
\]
The squared norm is multiplicative, by perpendicularity of $u\times v$ to $u,v$ and the identity $|u\times v|^2=|u|^2|v|^2-(u\cdot v)^2$. Take absolute values of the four final coordinates. This defines $\rho$ uniquely, without requiring the representations of a prime to be unique as arithmetic objects.

For $l=\bits(v)$, guess $l$ consecutive blocks each of $l$ bits. Require a nonempty nondecreasing list of primes followed by zero blocks, with product of the primes equal to $v$. The number of prime factors counted with multiplicity is at most $\log_2 v$. Primality is decidable deterministically in polynomial time \cite{AKS}. Unique factorization gives exactly one passing string. Intermediate products in the quaternion calculation have norm squared at most $v$, hence polynomial bit length. Compute the selected tuple and compare it with $a$. Use one transition for each specified guessed bit and deterministic operations everywhere else. This proves the claim.
\end{proof}

The lemma requires only verification with a unique successful branch. It is not an algorithm for deterministic polynomial-time selection on arbitrary integers. In particular, the proof below makes no such assumption for the two large gaps appearing in a binary length test.

\subsection{Length certification before sign certification}

Let $x$ be the original input and $n=\bits(x)$. Use signed variables $\delta,X,m,Y$, and three signed four-tuples $a,b,c$. Here and below $Y=2^m$ in a displayed system is a requirement to be implemented by equations. Put
\begin{align}
 \delta^2&=\delta,& x\delta&=0,& X&=x+\delta,\label{zero}\\
 m&=1+S(a),&Y&=2^m,\label{length1}\\
 2(X-S(b))&=Y,&X+1+S(c)&=Y .\label{length2}
\end{align}

\begin{lemma}\label{early}
Assume the power in \eqref{length1} is enforced for nonnegative exponents on bounded solutions. The system above forces $X=\max(1,x)$, $m=n$, $Y=2^n$. It does so without an assumption on the signs of the entries of $a,b,c$.
\end{lemma}
\begin{proof}
By the first equality in \eqref{length1}, $m\ge1$. Thus \eqref{length2} gives $2^{m-1}\le X\le 2^m-1$. In particular $X>0$. When $x>0$, \eqref{zero} gives $\delta=0$. For $x=0$ it gives $\delta=1$ by positivity of $X$. The assertion now follows from the uniqueness of binary length.
\end{proof}

At this stage many tuples are possible. Their magnitudes are small. All squares in the three representations are at most $\max(n-1,2^n-1)$, so every entry is strictly smaller in absolute value than $Y$. Once nonnegativity is enforced, these entries are digits to base $Y$.

With $d_1,\ldots,d_{13}$ the list consisting of $x$ followed by the entries of $a,b,c$ in that order, form
\begin{equation}\label{packed}
             z_0=1,\qquad z_j=Yz_{j-1}+d_j\ (1\le j\le13),
             \qquad z=z_{13}.
\end{equation}
The number of equations here is fixed. For nonnegative digits the resulting word has length $D=13n+1$. Its leading bit is $1$ and it has thirteen blocks of length $n$.

\begin{example}
For $x=0$ and $x=1$ the required length is one. The three represented numbers all vanish, so that $z$ is respectively $2^{13}$ or $2^{13}+2^{12}$. The prefix and the dedicated input block distinguish these inputs even though they use identical length certificates.
\end{example}

\subsection{The preliminary machine}

Construct a machine $N$ depending only on $M$ and the fixed procedure of Lemma~\ref{selector}. It computes the length of its input $z$ and requires it to be of the form $13m+1$ with $m\ge1$. It discards the leading $1$ and parses the remaining blocks. It verifies the binary length of the first decoded integer $x$ is $m$, allowing its one-letter zero representation. With $X=\max(1,x)$ it verifies in succession
\begin{equation}\label{canonical}
 \begin{aligned}
  a&=\rho(m-1),\\
  b&=\rho(X-2^{m-1}),\\
  c&=\rho(2^m-1-X).
 \end{aligned}
\end{equation}
It rejects negative arguments. Finally it runs $M$ on $x$. All operations have polynomial time in the length of $z$.

\begin{proposition}\label{packedunique}
For each input $x$ precisely one packed integer obtained from nonnegative tuples satisfying \eqref{zero}--\eqref{length2} passes the preliminary tests on some branch. On that integer precisely one preliminary path passes, and the accepting computations of $N$ correspond bijectively to the accepting computations of $M$.
\end{proposition}
\begin{proof}
Lemma~\ref{early} fixes all three arguments of $\rho$. The selected tuples satisfy the equations and are valid base-$Y$ digits. Lemma~\ref{selector} gives one passing preliminary branch for these choices and none for any others. The fixed input length and leading bit make the list of digits recoverable. The remaining branch choices are those of $M$.
\end{proof}

Apply Theorem~\ref{Nbox} to $N$. This fixes $F$ and $p$ before any parameters for the signed box are chosen. With $D=13m+1$ the desired conditions are
\begin{equation}\label{tosigned}
       F(z,w)=0,\qquad 0\le w_i\le H,\qquad H=2^{p(D)}-1 .
\end{equation}
There are now precisely two kinds of additional requirements. Powers of two at specific nonnegative indices must have unique certificates in the centred box, and finitely many specified expressions must be nonnegative there. The next two sections address them in this order.
\section{Signed Pell pairs and powers of two}\label{power}

The recurrence used here is a classical device in Diophantine representation \cite{Mat,DMR}. We retain the two-pair structure of \cite[Lemma 3.8]{Box}, but must handle signed indices and signed variables. It is important that the bound needed to select an index can be obtained before we know the input length inside the equations.

\subsection{Orientation}

For an integer $C\ge4$ put
\begin{equation}\label{recurrence}
 U_0(C)=0,\quad U_1(C)=1,\quad
 U_{j+2}(C)=C U_{j+1}(C)-U_j(C).
\end{equation}
Use the same identity to extend the sequence to $j<0$ and omit the argument $C$ when it is fixed. We have
\begin{equation}\label{recfacts}
 U_{-j}=-U_j,\qquad U_j\equiv j\pmod{C-2},\qquad
 (C-1)^j\le U_{j+1}\le C^j\quad(j\ge0).
\end{equation}
The first two statements follow by substitution in the recurrence. For the last, $U_1>U_0$ and the ratio from a positive term to its successor is between $C-1$ and $C$, by induction.

\begin{lemma}\label{pell}
Every integral pair satisfying
\begin{equation}\label{pelleq}
                         r^2-Crt+t^2=1
\end{equation}
has the form $\epsilon(U_i,U_{i+1})$ with $i\in\Z$ and $\epsilon=\pm1$. Conversely all these pairs are solutions. If $|r|,|t|<2^q$ with $q\ge1$, then $|i|\le q+1$.
\end{lemma}
\begin{proof}
The recurrence step $(r,t)\mapsto(t,Ct-r)$ preserves the form in \eqref{pelleq}. This proves the converse. Two nonzero coordinates of opposite sign give a value greater than one. Equal nonzero coordinates give a negative value. When one coordinate is zero the other is $\pm1$. By a possible overall sign change and an interchange it suffices to consider $0<r<t$. Then
\[
                        Cr-t=(r^2-1)/t\in[0,r).
\]
Replacing $(r,t)$ by $(Cr-t,r)$ is the inverse recurrence step, so descent ends at $(0,1)$. Interchange of consecutive terms is accounted for by the sign change and index $-i-1$. For $i\ge0$ the second coordinate has magnitude at least $2^i$. For $i<0$ the first has magnitude at least $2^{|i|-1}$. These imply the stated estimate.
\end{proof}

For $e\ge0$ impose \eqref{pelleq} and
\begin{equation}\label{orient}
              t-r=1+(C-2)\alpha,\qquad r=e+(C-2)\beta .
\end{equation}
We refer to these three equations as the selected pair at $(C,e)$. The first congruence distinguishes two orientations even for negative indices.

\begin{lemma}\label{selected}
If $C-2>q+1+e$ and $C-2>2$, a selected pair with coordinates of absolute value less than $2^q$ must be $(U_e,U_{e+1})$. Its two quotient variables are uniquely determined. Conversely that pair admits the two quotient variables.
\end{lemma}
\begin{proof}
By \eqref{recfacts}, $t-r\equiv\epsilon$ modulo $C-2$, so $\epsilon=1$. The second congruence gives $i\equiv e$ and $|i-e|\le q+1+e<C-2$. Thus $i=e$. Integrality of the corresponding quotients follows from \eqref{recfacts}.
\end{proof}

\subsection{A fixed system for the output of a power}

For a positive integer constant $K$ to be chosen, and original input $x$, set
\[
 C=x^2+K+e^2+10 .
\]
Use the selected pair $(r,t)$ at $(C,e)$. To impose $Y_e=2^e$ introduce
\[
              D'=C+t+Y_e^2+10
\]
and a selected pair $(h,k)$ at $(D',e)$. Finally require, with a signed quotient $j$,
\begin{equation}\label{powrel}
               Y_e=k+(2-D')h+(2D'-5)j .
\end{equation}
All variables are ordinary signed integers. A product of three variables in \eqref{pelleq} can be written using a uniquely determined intermediate product. We will account for this use of extra coordinates.

\begin{proposition}\label{signedpower}
Suppose $x^2+K>10(q+2)$ and $e\ge0$. In any solution inside the centred box of strict radius $2^q$ the equations force $Y_e=2^e$. All pairs and quotients are uniquely determined by $x,e$. For the intended value of $Y_e$ the equations always have those integer values before a size restriction is imposed.
\end{proposition}
\begin{proof}
Since $e^2\ge e$, Lemma~\ref{selected} gives the first pair. In particular $t\ge(C-1)^e\ge2^e$. Thus $D'>C$ and the lemma applies a second time. For any integer $D'\ge4$ the sequence
\[
                  U_{i+1}(D')+(2-D')U_i(D')
\]
begins with $1,2$ and satisfies the same recurrence as the $U_i(D')$. Modulo $2D'-5$ the sequence $2^i$ also satisfies it, since $4-2D'+1\equiv0$. Thus $Y_e\equiv 2^e\pmod{2D'-5}$. But
\[
           2D'-5=2C+2t+2Y_e^2+15>2^e+|Y_e|.
\]
This gives exact equality even if $Y_e$ initially had unknown sign. Each quotient is pinned down by an equality with nonzero multiplier. Conversely the recurrence gives all the divisibilities for the intended solution.
\end{proof}

It would be circular to require $D'>C$ using the sign constraint we have yet to build. The proof first determines $t$ using $C$ alone. Also, the term $Y_e^2$ protects against the unknown sign of the output. Replacing it by $Y_e$ could cause the second modulus to be small.

\subsection{Uniform choice of sizes}

Let $b>2$ be an integer larger than $\deg p+1$. With an integer $A$ to be chosen large, put
\begin{equation}\label{scale}
 s=(n+A)^b,\qquad q=s^3,\qquad K=(A+2)^{10b}.
\end{equation}
The notation $q$ in size estimates is the external bound. In equations defining $s$ use $m$ for $n$. Our three powers have exponents
\begin{equation}\label{exps}
                        m,\qquad s,\qquad p(13m+1).
\end{equation}

\begin{lemma}\label{sizes}
By increasing $A$ one can impose simultaneously for all $n=\bits(x)\ge1$
\begin{align}
     n+2,\ p(13n+1)+2&<s,\label{little}\\
             10(q+2)&<x^2+K .\label{big}
\end{align}
For each intended power in \eqref{exps} all the variables in the construction, including intermediate products used to write quadrics, have absolute value less than $2^q$.
\end{lemma}

\begin{proof}
The exponent choice gives \eqref{little} for large $n$ uniformly in $A\ge1$, and increasing $A$ covers the finite remaining set. For $n\le A$, $q\le(2A)^{3b}$ and the constant $K$ suffices for \eqref{big}. For $n>A\ge2$, $x^2\ge2^{2(n-1)}$ while $q\le(2n)^{3b}$. Exponential growth gives the assertion on this range by increasing $A$.

For the intended solution, write
\[
                    B_0=n+\log_2(K+1)+\log_2(s+1)+1 .
\]
The bit length of $C$ is $O(B_0)$, that of the first pair is $O(sB_0)$ and that of $D'$ is $O(sB_0)$. The second pair has bit length $O(s^2B_0)$. The quotients, and the fixed number of products and sums used to define all these quantities, also have bit lengths $O(s^2B_0)$. Constants here can depend on $b$ but are independent of $A,n$. Since $B_0=O_b(n+A)$, the ratio of the last bound to $s^3$ is $O_b((n+A)^{1-b})$. This tends uniformly to zero as $A$ increases.
\end{proof}

On an arbitrary bounded solution, begin with $m=1+S(a)$. Nonnegativity is known without any previous use of the bits of $x$. Proposition~\ref{signedpower} and \eqref{big} apply to this $m$ even if the putative value is very large. Once the first power is determined, Lemma~\ref{early} gives $m=n$. Only now do we use the second and third exponents, whose nonnegativity follows from this identification. This reasoning accounts for all solutions and does not assume the bounds on intended values as extra hypotheses.
\section{The one-sided test and the quadratic system}\label{wall}

The largest quantities require a different treatment from those in Lemma~\ref{sizes}. Products of numbers near the top of the box need not be admissible as new coordinates. In this section every equation involving such numbers is specified directly as a polynomial of degree at most two.

\subsection{A pair immediately below the bound}

Set
\[
 L=2^s,\qquad J=s^2,\qquad R=2^q-1=L^J-1.
\]
The integer $R$ will never be stored or computed by the system. Increase $A$ so that $J\ge2$, $L-2>q+1+J$ and $2J<L$. Use the equations
\begin{align}
       W&=LV-T,& V^2-WT&=1,\label{wallpell}\\
       T-V&=1+(L-2)\alpha,& V&=J+(L-2)\beta.\label{wallindex}
\end{align}
These are quadratic, with $J$ stored separately. Eliminating $W$ gives \eqref{pelleq} with $(C,r,t)=(L,V,T)$. By Lemma~\ref{selected} a bounded solution must satisfy
\[
                       V=U_J(L),\quad T=U_{J+1}(L),\quad W=U_{J-1}(L).
\]

\begin{lemma}\label{atwall}
The prescribed values of $V,T,W,\alpha,\beta$ lie in $[-R,R]$. They satisfy
\begin{equation}\label{step}
                   0\le R-T<V,\qquad VL\le R+1 .
\end{equation}
\end{lemma}

\begin{proof}
For $j\ge1$ put $d_j=L^j-U_{j+1}(L)$. Then $d_1=0$ and for $j\ge2$
\[
                      d_j=Ld_{j-1}+U_{j-1}(L).
\]
By \eqref{recfacts}, $1\le d_j\le(j-1)L^{j-2}$ for $j\ge2$, by induction starting at $d_2=1$. In particular $T\le L^J-1$ and
\[
       R-T=d_J-1 < J L^{J-2}
             <\tfrac12 L^{J-1}
             \le (L-1)^{J-1}\le V .
\]
The penultimate comparison follows by Bernoulli's inequality and $2J<L$. Also $V\le L^{J-1}$. Both $W$ and $V$ are smaller than $T$. The numerators of the quotients in \eqref{wallindex} have magnitude at most $2R$, and $L-2>2$. This proves all claims.
\end{proof}

In \eqref{wallpell} neither $LV$ nor $V^2$ is assigned to a new variable. The relation itself uses those products. This distinction keeps the radius exactly $R$.

\begin{proposition}\label{sign}
If a signed expression $v$ is used in the equation
\begin{equation}\label{affinetest}
                              u_v=Vv-T
\end{equation}
then $|u_v|\le R$ implies $v\ge0$. For every $0\le v\le L/2$ the unique integer $u_v$ in \eqref{affinetest} satisfies $|u_v|\le R$.
\end{proposition}
\begin{proof}
For $v\le-1$, $Vv-T\le -V-T<-R$ by \eqref{step}. On $[0,L/2]$ the expression is at least $-T\ge-R$ and at most $(R+1)/2-T\le R$.
\end{proof}

The implication and the range of guaranteed existence are deliberately asymmetric. The test will be applied to a variable and sometimes also to its complement with respect to a smaller upper bound. That pair of applications fixes the precise interval of interest.

\begin{example}
With $s=8$ and $J=64$, one has $L=256$, $R=2^{512}-1$. The gap between $R$ and $U_{65}(256)$ is at most $63\cdot256^{62}-1$, whereas the step $U_{64}(256)$ is at least $256^{63}/2$. The estimate covers all values $0\le v\le128$. This illustrates the interval test alone. The uniform construction uses a larger $s$ also to select the index by \eqref{wallindex}.
\end{example}

\subsection{Assembly}

Build the quadratic equations in the following order. This list specifies a finite conjunction over the integers.
\begin{enumerate}
\item Include \eqref{zero}--\eqref{length2}, using Section~\ref{power} for $Y$. Form $z$ by \eqref{packed}.
\item Set $s=(m+A)^b$, $J=s^2$, $D=13m+1$. Use Section~\ref{power} to set $L=2^s$ and $H=2^{p(D)}-1$. Include $F(z,w)=0$.
\item Include \eqref{wallpell}--\eqref{wallindex}.
\item Include \eqref{affinetest} for each entry of $a,b,c$, and for $w_i$ and $H-w_i$ for each $i$. In the latter case write $u=VH-Vw_i-T$ directly.
\end{enumerate}
The first two items use only a fixed number of ordinary arithmetic operations in addition to the selected pairs and quotient equations. Evaluate each required polynomial by a fixed sequence of additions and multiplications, with a new coordinate for each intermediate value, equated to its defining expression. This is the usual reduction to a system of quadrics, as in Skolem \cite{Skolem}. For known inputs to such a sequence it has a unique list of outputs without any size restriction.

\begin{theorem}[Quadratic form of the count]\label{signedquadratic}
The list gives a fixed system
\begin{equation}\label{quadratics}
            f_1(x,z')=\cdots=f_{a'}(x,z')=0
\end{equation}
of total degrees at most two. Its solutions in the centred cube of radius $R$ correspond bijectively to the accepting paths of $M$ on $x$.
\end{theorem}

\begin{proof}
On any bounded solution Section~\ref{power} first forces $m=n$ and the three powers, as proved after Lemma~\ref{sizes}. The pair in \eqref{wallpell} is then forced and Proposition~\ref{sign} implies all required nonnegativities. Thus the packed digits are genuine and $z$ has exactly $D$ bits. Both tests for $w_i$ show
\[
                     0\le w_i\le H=2^{p(\bits(z))}-1.
\]
It follows from Theorem~\ref{Nbox} that $w$ yields an accepting computation of $N$. In particular the tuples are the selected ones of \eqref{canonical}, so Proposition~\ref{packedunique} recovers an accepting computation of $M$.

For the reverse direction start with any such computation. Choose the selected four-square tuples and their unique successful preliminary branch. Use Theorem~\ref{Nbox} to obtain the corresponding $w$. Every quantity used in the interval tests lies in $[0,L/2]$ by \eqref{little}, including the complements $H-w_i$. Hence the test variables exist and are unique in the box. Lemmas~\ref{sizes} and \ref{atwall} take care of the recurrence variables and their quotients.

For completeness, consider also the ordinary intermediate values in the first two items. The packed number has $13n+1$ bits. The bit lengths of all $w_i$ are at most $p(13n+1)<s$. Each intermediate value in the fixed evaluation of $F$ has length $O_F(s+1)$, by adding bit lengths for products and allowing a further bit for a sum. The length certificate, the thirteen packing steps and the values of the fixed polynomials giving the exponents obey the same type of bound. Lemma~\ref{sizes} includes the products of the power tests. Taking $A$ larger if necessary ensures every such length is less than $q$ uniformly. All the other equations were written directly. This proves existence with the common bound.

All coordinates for fixed packed digits and fixed $w$ are uniquely determined, by the preceding pair and quotient arguments and the ordered arithmetic operations. The only preliminary branch that can succeed is the one in Proposition~\ref{packedunique}. The two maps are therefore inverse. The direction from the bounded tuple to the accepting path uses the deterministic decoding in Theorem~\ref{Nbox} and discards the preliminary part of the computation. Every bit length it processes is polynomial in $n$.
\end{proof}

\begin{remark}
A larger radius allowed for a subset of the auxiliary variables can invalidate the argument. For instance, a slack of $V$ at the negative end of the interval for $u_v$ can admit the value $v=-1$. The exponent $q$ in Theorem~\ref{main} belongs to the representation as much as the polynomial does.
\end{remark}
\section{A smooth quartic with one lift}\label{geometry}

This section uses only the bound $|x|\le R$, integrality and the quadratic degrees in \eqref{quadratics}. We state the construction independently of the machine so that its local and geometric properties can be used with other systems.

\subsection{Construction}

Let $f_1,\ldots,f_e\in\Z[x,w_1,\ldots,w_h]$ have total degrees at most two. Write
\[
                      F_i(u,y,w)=u^2 f_i(y/u,w/u).
\]
The right side denotes the homogeneous degree-two polynomial obtained by clearing the powers of $u$, including when $f_i$ is constant or linear. We use a new copy $y$ of the parameter. For $u=1+4t$ put
\begin{equation}\label{quartic}
 \begin{split}
 G(x,t,y,w,B,v)={}&\frac{u^4-1}{16}+\sum_{i=1}^e F_i(u,y,w)^2\\
                 &+(B-u^2)^2+(uy-xB)^2+\sum_{j=1}^6 v_j^2 .
 \end{split}
\end{equation}
Here $B$ is one new variable and $v$ consists of six variables. The first term is the integer polynomial
\[
                         t+6t^2+16t^3+16t^4 .
\]
The total degree is exactly four since the coefficient of $t^4$ is positive and no term has higher degree. We use six squares for the geometric conclusions below. The integral correspondence alone would not need them.

\begin{proposition}\label{integer}
For every $x\in\Z$ the integral points of \eqref{quartic} with $G=0$ are obtained from the integral solutions of $f_i(x,w)=0$ by adjoining precisely
\[
                       t=0,\qquad B=1,\qquad y=x,\qquad v=0.
\]
For every $R\ge\max(|x|,1)$ this restricts to a bijection in the common cube of radius $R$.
\end{proposition}
\begin{proof}
For integral $t$, $u$ is nonzero and congruent to one modulo four. Thus $u^4\ge1$ and equality requires $u=1$ since $u=-1$ is excluded. All terms in \eqref{quartic} are nonnegative. Vanishing forces the displayed values and then exactly the original system. All added values lie in the required cube. Conversely they give a zero for each original solution.
\end{proof}

The factor $4$ in $1+4t$ has two roles. It eliminates the unwanted sign over the integers, and gives an odd linear coefficient after division by $16$. The latter will guarantee smoothness over the prime two.

\begin{corollary}\label{realextension}
For every totally real number field $K$ and $x$ in its ring of integers $\mathcal O_K$, the same integral correspondence holds over $\mathcal O_K$. It preserves any bound $\max_\sigma|\sigma(\cdot)|\le R$ on the unknowns when $R$ is at least $1$ and $\max_\sigma|\sigma(x)|$. Here $\sigma$ ranges over the embeddings into $\R$.
\end{corollary}
\begin{proof}
The equation gives $|\sigma(u)|\le1$ at each embedding, by the nonnegativity of the other terms. The element $u$ is nonzero since $-1/4$ is not an algebraic integer. The absolute norm of $u$ is a positive integer bounded above by one. Hence equality holds at each embedding. This implies $u=1$ or $u=-1$, and $-1/2$ is not an algebraic integer either. The sum of squares then forces the other coordinates just as over $\Z$.
\end{proof}

This corollary concerns the last transformation of the equations. The preceding discrete count need not persist on enlarging the coefficient ring.

\subsection{Relative smoothness and rational fibres}

\begin{theorem}\label{smooth}
Projection of \eqref{quartic} with $G=0$ to the $x$-line is smooth and surjective over $\Z$. Every geometric fibre is integral and rational. Above characteristic two the family is isomorphic to affine space over the parameter line.
\end{theorem}

\begin{proof}
In odd characteristic or characteristic zero use $u$ in place of $t$. With $x$ fixed, $G+1/16$ is homogeneous of weighted degree four for weight one on $u,y,w$ and weight two on $B,v$. Euler's identity gives
\[
 uG_u+yG_y+\sum_i w_i G_{w_i}
                 +2BG_B+2\sum_j v_jG_{v_j}=4(G+1/16).
\]
At a zero of $G$ the right side is $1/4$, nonzero. In characteristic two the first term of \eqref{quartic} reduces to $t$ and the rest is a square independent of $t$, since $u=1$. The equation eliminates $t$ and gives the asserted affine-space description. In particular the derivative in $t$ is one. In each characteristic the relative partial derivatives generate the unit ideal on the corresponding hypersurface locally at each point. The relative hypersurface criterion for smoothness applies \cite{Stacks}.

For an algebraically closed field of characteristic other than two, write $G=\sum v_j^2+P$ with $P$ independent of $v$. Over the fraction field of the polynomial ring in the remaining coordinates this polynomial cannot factor. A factorization into two linear polynomials in $v$ would give a homogeneous quadratic part of rank at most two, whereas the rank is six. The polynomial is primitive, as is seen from the coefficient of $v_1^2$. Gauss's lemma shows that the whole fibre is integral. If $\iota^2=-1$, the first two squares have product form
\[
                 v_1^2+v_2^2=(v_1+\iota v_2)(v_1-\iota v_2).
\]
The corresponding change is invertible. On the open set where the first factor is nonzero the equation eliminates the second one. This open set is nonempty and isomorphic to a product of affine space and the multiplicative group. This proves rationality. The geometric fibres in all characteristics are nonempty, proving surjectivity.
\end{proof}

\subsection{Sections over local rings}

There is a common section away from two. Put
\begin{equation}\label{halfinverse}
   t=-1/4,\quad y=0,\quad w=0,\quad B=0,\quad
              v=(1/4,0,0,0,0,0).
\end{equation}
Then $u=0$ and each $F_i$ is zero by homogeneity. This gives a section over $\Z[1/2]$ with coordinates independent of $x$.

\begin{proposition}\label{localsection}
There is a section independent of $x$ over $\Z_2$. In particular every positive modulus admits one solution valid simultaneously for all input parameters.
\end{proposition}
\begin{proof}
Set $y=w=B=v=0$. The resulting univariate polynomial is
\[
                 g(t)=\frac{(1+4t)^4-1}{16}
                    +\Big(1+\sum_i F_i(1,0,0)^2\Big)(1+4t)^4 .
\]
Modulo two it is linear with derivative one. Starting with its unique root modulo two, a root $a$ modulo $2^j$ lifts uniquely to one of $a,a+2^j$ modulo $2^{j+1}$ since $g'(a)$ is odd. Iteration gives a root in $\Z_2$. For odd prime powers use \eqref{halfinverse}, and combine the respective coordinates by the Chinese remainder theorem.
\end{proof}

These sections give a uniform distinction between the counting problem and any test of the existence of points modulo finitely many moduli. The sections need not lie in an integer box. The same distinction holds if one asks for a solution over the reals and all the $p$-adic rings simultaneously.

\subsection{Counts over finite fields}

We record how much of the finite-field count is forced by the six squares. This observation applies to every quadratic system in this section.

\begin{proposition}\label{pointcount}
Let $Q$ be odd and fix a fibre over $\F_Q$. Use $P=G-\sum_jv_j^2$ and let $r=h+3$ count the variables $t,y,w,B$. Write $Z_P$ for the number of zeros of $P$ in $\F_Q^r$ and $\chi$ for the quadratic character of $\F_Q^\times$. The number of points in the fibre is
\[
                   Q^{r+5}+\chi(-1)Q^2(Q Z_P-Q^r).
\]
For even $Q$ it is $Q^{r+5}$.
\end{proposition}

\begin{proof}
The even case follows from Theorem~\ref{smooth}. In odd characteristic let $\psi$ be a nontrivial additive character and extend $\chi$ by zero at zero. The sum $\sum_t\psi(at^2)$ for $a\ne0$ is $\chi(a)S$ where $S=\sum_t\chi(t)\psi(t)$, by counting the roots of squares and using character orthogonality. We recall the short Gauss sum calculation \cite{LN}. Conjugation gives $\overline S=\chi(-1)S$. In the expression for $|S|^2$, write the two nonzero indices as $zy,y$. The sum over $y\ne0$ of $\psi((z-1)y)$ is $Q-1$ at $z=1$ and $-1$ otherwise. Thus $|S|^2=Q$ and $S^2=\chi(-1)Q$. For a fixed value $P=c$ the number of solutions in $v$ is
\[
 Q^{-1}\Big(Q^6+\chi(-1)Q^3\sum_{a\ne0}\psi(ac)\Big)
          =Q^5+\chi(-1)Q^2(Q\mathbf 1_{c=0}-1).
\]
Summation over the remaining variables proves the formula.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} from Theorem~\ref{Nbox}]
Apply Proposition~\ref{integer} to Theorem~\ref{signedquadratic}. Its bound satisfies $R\ge\max(1,x)$ by \eqref{little}. The added coordinates are forced, so decoding is preserved. Theorem~\ref{smooth}, \eqref{halfinverse} and Proposition~\ref{localsection} give the geometric and local assertions. The converse is the offset guessing argument of Corollary~\ref{up}.
\end{proof}
\section{Natural boxes and unique arithmetic witnesses}\label{naturalstart}

We now give the proof of Theorem~\ref{Nbox}. It is independent of the preceding signed argument. The idea in \cite[Sections 3.1--3.6]{Box} is to simulate many small operations by a fixed list of arithmetic conditions. The moduli specifying the operations must themselves be forced. If one could choose different primes to carry a computation, each computation could give many different witnesses.

\subsection{Conventions for the natural-number proof}

In this part write $z$ for the input and $n=\bits(z)$. A collection of equations always means a \emph{fixed finite} collection. A number of intermediate variables depending on $n$ is not allowed. A finite family of natural-number polynomial equations gives one equation over $\Z$ by summing the squares of the differences of their two sides.

In proofs we describe longer lists indexed by primes or by cells of a computational history. Those lists describe the meaning of integers in the equations. The lists are not themselves tuples of unknowns. Below we give the equations for which that distinction is particularly important.

We say a list of conditions with auxiliary variables is \emph{functional} for a proposed relation in a stated range if the following hold.
\begin{enumerate}
\item In the common box every solution implies the relation.
\item For true instances in the stated range there is exactly one extension to those auxiliary variables in the box.
\item The intended extension can be found in polynomial time in $n$ when the numerical parameters satisfy the specified size bounds.
\end{enumerate}
The ranges used for existence will either be explicit or follow from a preceding functional condition. For soundness we will need a few relations with parameters not known in advance to have the intended sizes. For those we prove the required implications independently of the existence bounds.

For example $a\le b$ uses $a+r=b$. Strict inequalities have the additional unit on the smaller side. Remainder upon division by a positive divisor $d$ uses
\[
                     a=dj+r,\qquad r+1+h=d .
\]
If $a,b$ are given by polynomial expressions with signed coefficients, their difference can be used directly. The congruence $a\equiv b\bmod d$ can be imposed by
\[
          a-b=d(j_+-j_-),\qquad j_+j_-=0.
\]
Here and throughout this part the variables range over $\N$. In particular a vanishing difference forces $j_+=j_-=0$. Rational comparisons with proven positive denominators are cleared by multiplication.

\begin{lemma}\label{gcd}
There are functional conditions for $\gcd(a,b)=1$ with $a\ge0,b>0$, and for $d=\gcd(a,b)$ on the same domain. All auxiliary lengths are bounded by a constant times the sum of the input lengths plus a constant.
\end{lemma}
\begin{proof}
Use $0\le v<b$ and $av\equiv1\bmod b$. There is one residue if $\gcd(a,b)=1$, including $v=0$ when $b=1$. Otherwise there is none. For the second assertion impose $d\ge1$, $a=da'$, $b=db'$ and coprimality of $a',b'$. The positive common divisor with coprime quotients is unique. The extended Euclidean algorithm gives the required extension in polynomial time. All multiples, slacks and residues have the asserted size.
\end{proof}

Iterating with a fixed number of arguments gives the analogous conditions for a fixed list with some known positive entry, starting with that entry. To require that two expressions differ one can write $(a-b)^2=1+w$. All slacks and quotients in these conventions have polynomial bit lengths on polynomial-length operands, since the expressions have fixed degree. In particular using a congruence with a potentially large divisor will cost at most a polynomial number of bits.

\subsection{One bound for all powers}

We explain the treatment of exponentiation before choosing any particular bound. Fix a large positive integer $\kappa$ and let $V=z+\kappa$. Suppose all variables in the entire representation have fewer than $V$ bits. This will follow from the final choice of the box. For $g\ge2$, $e\ge0$ and proposed $y\ge0$, put
\[
             C=V+g+e+5,\qquad D=C+t+g^2+y+10,
\]
where $t$ is obtained in the next display. Use
\begin{align}
 r^2-Crt+t^2&=1,&r<t,\qquad r&\equiv e\pmod{C-2},\label{naturalpaira}\\
 h^2-Dhk+k^2&=1,&h<k,\qquad h&\equiv e\pmod{D-2}.\label{naturalpairb}
\end{align}
Finally impose
\begin{align}
 y&\equiv k+(g-D)h\pmod{Dg-g^2-1}.\label{naturalpairc}
\end{align}

\begin{lemma}[Powers in a natural box]\label{naturalpower}
Under the bit restriction just stated the equations \eqref{naturalpaira}--\eqref{naturalpairc} force $y=g^e$ and determine all auxiliary variables uniquely. At the correct output their intended values have bit lengths polynomial in
\[
                 e+1,\quad \bits(g),\quad n,\quad\bits(\kappa)
\]
and can be constructed in time polynomial in these quantities.
\end{lemma}
\begin{proof}
By the descent of Lemma~\ref{pell} with $0\le r<t$, the pair is $(U_i(C),U_{i+1}(C))$ for $i\ge0$. Now $i\le\log_2 t<V$ and $e<C-2$. Thus the first congruence forces $i=e$. The same argument works at $D$. Modulo $Dg-g^2-1$ the sequence $U_{i+1}(D)+(g-D)U_i(D)$ begins with $1,g$ and obeys the same recurrence as $g^i$. We have
\[
           Dg-g^2-1>D>\max(t,y),\qquad t\ge (C-1)^e\ge g^e.
\]
This proves the output claim. Each quotient uses the signed-difference convention.

In the intended solution, the first pair and $y$ have bit lengths at most a constant times $1+(e+1)\bits(C)$. The bit length of $D$ is at most a constant times this same bound. The second pair therefore costs $O((e+1)^2(\bits(C)+1))$ bits. The equations then give the stated bounds also for the remaining variables. Computing $e$ recurrence steps suffices at each parameter.
\end{proof}

The exponent in this lemma may grow polynomially in $n$ as a \emph{value}. The base need only have polynomial \emph{bit length}. A binomial coefficient whose top argument is a large integer will require particular care for precisely this reason.

\begin{lemma}[The final box]\label{budget}
Suppose a fixed list of conditions using Lemma~\ref{naturalpower} has the following properties.
\begin{enumerate}
\item In any natural solution with all variables of fewer than $z+\kappa$ bits, soundness and uniqueness for each represented object hold.
\item For each intended object, all required coordinates have bit lengths at most $C_0(n+\bits(\kappa)+1)^{C_0}$ for a fixed integer $C_0\ge1$ independent of $\kappa$.
\end{enumerate}
One can fix $\kappa$ and an integer polynomial $p(n)$ giving the two properties in a single common box $[0,2^{p(n)})$.
\end{lemma}
\begin{proof}
Take $\kappa=2^d$, $p(n)=C_0(n+d+2)^{C_0}+1$. For $n\le d$, $p(n)<2^d$ once $d$ is large. For $n>d$, $p(n)\le C_0(2n+2)^{C_0}+1<2^{n-1}\le z$ by taking $d$ larger. Then $p(n)<z+\kappa$ for every input including zero. Every intended assignment fits and all assignments in the box satisfy the bit restriction. These choices are effective by elementary polynomial and exponential comparisons.
\end{proof}

\subsection{Length and other small exponents}

For $a>0$ the relation $u=\bits(a)$ is imposed by
\[
                       u\ge1,\qquad 2^{u-1}\le a<2^u.
\]
The powers are understood through Lemma~\ref{naturalpower}. To use this at zero for the original input set $\delta^2=\delta$, $z\delta=0$ and $z+\delta\ge1$, then apply the positive test to $z+\delta$. There is no nonnegativity difficulty over $\N$.

To illustrate a subtlety, a putative solution may declare an exponent $u$ much larger than the polynomial size needed on an intended assignment. Its congruence test in \eqref{naturalpaira} is still sound, since $C$ contains $u$ additively and both the declared index and the actual index are strictly below $C-2$. This is why the soundness argument for a power does not require an additional preliminary inequality asserting that the exponent is small.
\section{A rational logarithm estimate with unique witnesses}\label{pade}

The next task is to impose $\binom{T}{U}$ when $U$ has polynomial value but $T$ may have exponential value. Raising a large base to the exponent $T$ could exceed every polynomial bit bound. The method of \cite[Lemmas 3.11--3.12]{Box} uses two rational logarithm estimates whose order is $U+1$. We give the details because a small error alone need not specify a unique rational certificate.

\subsection{The two polynomial sequences}

For $j\ge0$ let
\[
       P_j(t)=\frac{1}{j!}\frac{d^j}{dt^j}\big[t^j(1-t)^j\big]
             =\sum_{h=0}^j\binom{j}{h}^2(-t)^h(1-t)^{j-h}.
\]
The equality follows by the product rule. These are shifted Legendre polynomials, normalized to take value $1$ at zero. We recall the relevant facts rather than use a normalization convention from a table of orthogonal polynomials. For the general connection of rational approximation and quadrature see \cite{BGM,Gautschi}.

For $y>0$ set $\pi_j(y)=P_j(-y)$. In particular $\pi_j(y)\ge y^j$. Divide $P_j(t)-P_j(-y)$ by $t+y$ in $\Z[t,y]$. Put
\[
     \kappa_j(y)=-\int_0^1\frac{P_j(t)-P_j(-y)}{t+y}\,dt,
       \qquad \varepsilon_j(y)=\int_0^1\frac{P_j(t)}{t+y}\,dt.
\]
Here $\kappa_j$ is a polynomial in $y$, unrelated to the size constant $\kappa$ of Section~\ref{naturalstart}. We have $\pi_0=1$, $\kappa_0=0$. Termwise integration in the polynomial quotient gives
\[
               \kappa_j\in\lc(1,\ldots,j)^{-1}\Z[y],\qquad
               \deg \kappa_j\le j-1 \quad(j\ge1).
\]
Integrate by parts $j$ times. The factor $t^j(1-t)^j$ and its derivatives of order less than $j$ vanish at both endpoints. We obtain
\begin{equation}\label{errorlog}
 \begin{aligned}
 \varepsilon_j(y)
    &=\pi_j(y)\log(1+1/y)-\kappa_j(y)\\
    &=\int_0^1\frac{t^j(1-t)^j}{(y+t)^{j+1}}\,dt
     \ \in (0,y^{-j-1}).
 \end{aligned}
\end{equation}
Consequently
\begin{equation}\label{lambdaerror}
           0<\log(1+1/y)-\lambda_j(y)<y^{-2j-1},
                  \qquad \lambda_j(y)=\frac{\kappa_j(y)}{\pi_j(y)} .
\end{equation}

\begin{lemma}\label{determinant}
For $j\ge1$ one has the polynomial identity
\[
              \pi_{j-1}\kappa_j-\pi_j\kappa_{j-1}=\frac2j .
\]
\end{lemma}
\begin{proof}
By \eqref{errorlog} the left side equals
$\pi_j\varepsilon_{j-1}-\pi_{j-1}\varepsilon_j$. As $y\to\infty$ the second product tends to zero. The leading coefficient of $\pi_j$ is $\sum_h\binom jh^2=\binom{2j}j$, by the binomial theorem. The limit of $y^j\varepsilon_{j-1}$ is $\int_0^1 t^{j-1}(1-t)^{j-1}\,dt$ by uniform convergence. Integration by parts, or the beta integral, gives the latter value as $(j-1)!^2/(2j-1)!$. Their product is $2/j$. A polynomial with a finite limit at positive infinity is constant.
\end{proof}

\subsection{Monotonicity for selection by adjacent values}

We need a monotonicity assertion at a variable argument $y$. The sign of the error term in \eqref{lambdaerror} by itself would not control the ordering at very close arguments.

\begin{lemma}\label{gauss}
For every $j\ge1$ there are $j$ distinct real numbers $\theta_i\in(0,1)$ and positive $w_i$ with $\sum_i w_i=1$ such that for all $y>0$
\[
                       \lambda_j(y)=\sum_{i=1}^j\frac{w_i}{y+\theta_i}.
\]
In particular $\lambda_j$ is strictly decreasing, positive and less than $1/y$. For $0<y<y'$,
\[
            0<\lambda_j(y)-\lambda_j(y')\le\frac{y'-y}{y^2}.
\]
\end{lemma}
\begin{proof}
Integration by parts gives orthogonality of $P_j$ to all polynomials of degree $<j$ on $[0,1]$ with Lebesgue measure. If it had fewer than $j$ sign changes on $(0,1)$, multiplying by the product of the linear factors at those sign changes would give a nonzero polynomial of constant sign with integral zero. Hence $P_j$ has precisely $j$ simple roots $\theta_i$ in that interval.

Let $L_i$ be the cardinal interpolation polynomials of degree at most $j-1$ on the $\theta_i$, so $L_i(\theta_k)=\mathbf 1_{i=k}$. Put $w_i=\int_0^1L_i(t)\,dt$. Interpolation integrates all polynomials of degree less than $j$ with these weights, and division by $P_j$ extends this property through degree $2j-1$ by orthogonality. Applying it to $1$ and $L_i^2$ gives $\sum_i w_i=1$ and $w_i=\int_0^1L_i^2>0$.

The polynomial $(1-P_j(t)/\pi_j(y))/(y+t)$ has degree at most $j-1$, takes the values $1/(y+\theta_i)$ at the nodes and has integral $\lambda_j(y)$. This proves the formula. Subtracting two such sums proves the remaining assertions.
\end{proof}

\subsection{Reading the denominators from powers}

Let $a,b$ be positive integers and let $j\ge0$. Write
\[
            p_j=p_j(a,b)=b^j\pi_j(a/b)
              =\sum_{h=0}^j\binom jh^2a^h(a+b)^{j-h}.
\]
In particular $p_0=1$. The coefficient of $X^j$ in
\[
                         ((X+a)(X+a+b))^j
\]
is $p_j$. All coefficients are nonnegative and their sum is $((1+a)(1+a+b))^j$. Thus for
\[
                     R_0=((1+a)(1+a+b))^j+1
\]
there is no carry in evaluation at $X=R_0$. The equations
\[
       ((R_0+a)(R_0+a+b))^j
              =h R_0^{j+1}+p_j R_0^j+l,\qquad
              0\le l<R_0^j,\quad 0\le p_j<R_0
\]
specify the denominator by unique division. At $j=0$ these give $l=h=0$, $p_j=1$. Only a fixed number of powers is used. Each exponent is at most $j+1$, and the bit lengths of all bases are polynomial in $j+1,\bits(a),\bits(b)$. The arithmetic of Section~\ref{naturalstart} applies.

\subsection{A primitive integer certificate}

Fix $\nu\ge2$. Assume $y=a/b\ge(2\nu)^{8\nu}$. We will use two cases
\[
   b=1,\qquad\text{or}\qquad
   a\ \text{odd and } b\ \text{a power of two exceeding }4^\nu.
\]
Let $C_\nu=\nu^\nu$. Write $q_j=b^j\kappa_j(a/b)$ for $j=\nu,\nu-1$. The numbers $q_j$ are nonnegative rationals. If $l_\nu=\lc(1,\ldots,\nu)$, then $l_\nu q_j\in\Z$ since $\deg\kappa_j\le j-1$. In particular $l_\nu\le\nu!\le C_\nu$. We will not need to impose this least common multiple as a variable.

\begin{lemma}\label{primitive}
The following conditions have precisely one solution in $D,Q,Q'\in\N$:
\begin{align}
 1\le D&\le C_\nu,\qquad \gcd(D,Q,Q')=1,\label{prim1}\\
 \nu(p_{\nu-1} Q-p_\nu Q')&=2D b^{2\nu-1},\label{prim2}\\
                    a Q&\le bD p_\nu .\label{prim3}
\end{align}
For that solution,
\[
                  Q=D q_\nu,\qquad Q'=D q_{\nu-1},
           \qquad \lambda_\nu(y)=\frac{Q}{D p_\nu}.
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{determinant}, clearing powers of $b$ gives
\[
               \nu(p_{\nu-1} q_\nu-p_\nu q_{\nu-1})=2b^{2\nu-1}.
\]
Choose the smallest $D>0$ clearing the denominators of both $q_\nu,q_{\nu-1}$. It divides $l_\nu$, and $(D,D q_\nu,D q_{\nu-1})$ is primitive. Lemma~\ref{gauss} gives the last inequality.

For any solution, subtracting $D$ times the rational identity gives
\[
           (Q-Dq_\nu,Q'-Dq_{\nu-1})=\sigma(p_\nu,p_{\nu-1})
\]
with $\sigma\in\Q$. Write $g=\gcd(p_\nu,p_{\nu-1})$. Then $l_\nu g\sigma$ is integral and
\[
                            g\mid 2l_\nu b^{2\nu-1}.
\]
When $b=1$ we have $g\le2l_\nu$. In the second case the odd part divides $l_\nu$, while
\[
                     p_\nu\equiv\binom{2\nu}{\nu}a^\nu\pmod b .
\]
As $a$ is odd and $0<\binom{2\nu}\nu\le4^\nu<b$, the power of two dividing $p_\nu$ is at most $4^\nu$. In either case $g\le 2\cdot4^\nu l_\nu$.

If $\sigma\ne0$, its magnitude is at least $1/(2\cdot4^\nu C_\nu^2)$. But $Q$ and $Dq_\nu$ both lie between $0$ and $Dp_\nu/y$, whence $|\sigma|\le C_\nu/y$. This is strictly smaller than the lower bound because
\[
                    2\cdot4^\nu C_\nu^3 < (2\nu)^{8\nu}.
\]
Thus $\sigma=0$. Primitivity forces the smallest common denominator, proving uniqueness.
\end{proof}

\begin{remark}
Without \eqref{prim1} in its primitive form, every permitted multiple of the least denominator would produce a different witness even though the resulting rational approximation was the same. Functional arithmetic must fix the representation of the rational number as well as its value.
\end{remark}

\begin{proposition}\label{padefunctional}
On the stated domain one can use $\lambda_\nu(a/b)$ in rational comparisons by a fixed functional list of natural-number conditions. For intended inputs of polynomial $\nu$ and polynomial bit lengths of $a,b$, the intended certificates are computable in polynomial time and have polynomial bit lengths, including the dependence on $n,\bits(\kappa)$ from the power conditions.
\end{proposition}
\begin{proof}
The two denominators are obtained by the power readings. Test \eqref{prim1}--\eqref{prim3} by Section~\ref{naturalstart}, taking the power of $b=1$ to be the constant one in that use. All powers on other bases have base at least two. Unique determination follows from the lemma. For construction one can compute the $P_j$ by the displayed binomial expansion, perform polynomial division and integrate the polynomial quotient exactly, then use rational arithmetic to find the common denominator. These operations take a polynomial number of steps on quantities of polynomial bit length. In detail, the coefficients of $P_j$ have bit length $O(j+1)$ by its expansion. Division by $t+y$ at a rational $y=a/b$ introduces powers of $a,b$ of exponent at most $j$, and the integration denominators divide $j!$. Even using $j!$ as a common denominator costs $O(j\log(j+1))$ additional bits. The remaining operations are products, divisions, Euclidean algorithms and the fixed lists of powers already bounded.
\end{proof}
\section{Long binomial arguments}\label{binomial}

Let $T\ge0$ and $U\ge1$ be integers. We seek a polynomial representation of $\binom{T}{U}$ using witnesses of bit length polynomial in $\bits(T)$ and $U$. We need another output as well, a partial binomial sum
\begin{equation}\label{partial}
                  W_{U,B}(T)=\sum_{j=0}^U\binom Tj B^{U-j}.
\end{equation}
The convention is that $\binom Tj=0$ for $j>T$. The base $B$ can be imposed externally in the equations so long as it satisfies an explicit lower bound. This freedom lets us choose $B\equiv1$ modulo a later modulus.

\subsection{Forcing a nearby argument}

First let $T\ge1$. Set
\[
          \nu=U+1,\qquad
          B_{\min}=\big((2\nu)^8(2T+2)\big)^{2\nu}.
\]
Take $B\ge B_{\min}$ and define
\begin{align}
              b&=2^{(U+3)\bits(B)},&
              \delta&=B^{-U-1},&
              \theta&=T\lambda_\nu(B).
\end{align}
Then $b\ge B^{U+3}>4^\nu$ and $\sqrt B\ge(2\nu)^{8\nu}$. We shall repeatedly use
\[
        B\ge 2^{16},\qquad
        T\le\sqrt B/16,\qquad B\ge 64 T^{U+1}.
\]
Each follows from the chosen $B_{\min}$ for $\nu\ge2$.

\begin{lemma}\label{cross}
There is exactly one odd integer $a\ge3$ satisfying
\begin{align}
            (a-2)^2&\ge b^2 B,\label{cross1}\\
        \lambda_\nu(a/b)&\le\theta+\delta<
                  \lambda_\nu((a-2)/b).\label{cross2}
\end{align}
It satisfies $0\le\theta+\delta-\lambda_\nu(a/b)<\delta$ and $a\le 2bB+4$.
\end{lemma}
\begin{proof}
Let $a_0$ be the first odd integer at least $b\sqrt B$. By Lemma~\ref{gauss},
\[
      \lambda_\nu(a_0/b)>\frac1{\sqrt B+2/b+1}
                              >\frac1{2\sqrt B}.
\]
Meanwhile $\theta+\delta\le T/B+B^{-2}<1/(2\sqrt B)$. At the first odd integer at least $2bB$, the value of $\lambda_\nu$ is less than $1/(2B)$ while $\theta>1/(B+1)$. Strict decrease forces exactly one crossing, with the lower argument at least $a_0/b$. This proves the size bound and \eqref{cross1}. For the error, by the difference estimate in Lemma~\ref{gauss},
\[
  0\le\theta+\delta-\lambda_\nu(a/b)
      <\lambda_\nu((a-2)/b)-\lambda_\nu(a/b)
      \le\frac{2}{bB}<\delta .
\]
\end{proof}

The symbol $\sqrt B$ in this proof serves only in estimates. The test \eqref{cross1} with $a\ge3$ is a polynomial inequality, and oddness is imposed by the unique $u$ with $a=2u+1$. The conditions ensure that both logarithm certificates in \eqref{cross2} meet the hypotheses of Lemma~\ref{primitive}.

\subsection{Rounding once}

Let $z'=1+b/a$ and $z_*=(1+1/B)^T$. The estimates of Section~\ref{pade} and Lemma~\ref{cross} imply
\begin{align}
 |\log z'-\log z_*|
 &\le B^{-(2\nu+1)/2}+\delta+T B^{-2\nu-1}\notag\\
 &\le 3 B^{-U-1} .\label{logcompare}
\end{align}
Here $\theta<\lambda_\nu(a/b)\le\theta+\delta$. We have $z'\le1+B^{-1/2}<2$, and $z_*\le\exp(T/B)<2$. The mean value theorem applied to the exponential gives
\begin{equation}\label{roundederr}
                 B^U|z'-z_*|\le 6/B<1/8.
\end{equation}
The omitted terms of the binomial expansion have size
\[
 0\le B^U z_*-W_{U,B}(T)
    \le \sum_{j>U}T^j B^{U-j}
    =\frac{T^{U+1}}{B(1-T/B)}<1/8 .
\]
Consequently the unique integer $W$ satisfying
\begin{equation}\label{round}
                 -a<2\big(B^U(a+b)-aW\big)<a
\end{equation}
is $W_{U,B}(T)$. The strict inequalities leave room on both sides, including when $T<U$.

\begin{theorem}[Functional binomial evaluation]\label{binom}
There are fixed functional natural-number conditions yielding $W_{U,B}(T)$ on the domain $T\ge1$, $U\ge1$, $B\ge B_{\min}$, and yielding $\binom TU$ when only $U\ge1$, $T\ge0$ are given. The intended bit lengths and construction times are polynomial in
\[
                U,\quad\bits(T),\quad\bits(B),\quad n,\quad\bits(\kappa),
\]
where $\bits(B)$ can be omitted for the second version.
\end{theorem}
\begin{proof}
For the sum use the displayed powers, \eqref{cross1}--\eqref{cross2} and \eqref{round}. All rational expressions have proven positive denominators. The required $a$ is found by binary search along the odd integers of the indicated interval using Proposition~\ref{padefunctional}. Its bit length is polynomial in $U,\bits(B)$. So is that of $b$, since its exponent is $(U+3)\bits(B)$. All other exponents in this application are of polynomial value in the displayed parameters. In computing $W$ one can use the explicit sum, or the rounding procedure. In particular $W<2B^U$.

For a single coefficient and $T\ge1$, choose $B=B_{\min}$, whose bit length is polynomial in $U,\bits(T)$. Then the least nonnegative residue of $W$ modulo $B$ is exactly $\binom TU$, since the latter is at most $T^U<B$. For $T=0$ one can avoid any disjunction by passing $T+\epsilon$ with $\epsilon^2=\epsilon$, $\epsilon T=0$ and $T+\epsilon\ge1$, then multiplying the coefficient by $1-\epsilon$. For $U\ge1$ the result is correct and the auxiliary data of this branch are still forced.
\end{proof}

The proof never takes a power with exponent $T$. The much smaller quantity $\bits(B)$ is used as part of an exponent, and it was computed by a functional list of conditions in Section~\ref{naturalstart}. The number of powers imposed is constant even as the accuracy of the approximation increases.

\subsection{Factorials and all primes in an interval}

We record two consequences. The first avoids introducing a sequence of intermediate factorials, whose length would vary with $U$.

\begin{lemma}\label{factorial}
For $U\ge2$ the relation $F=U!$ has a fixed functional realization with intended bit lengths and computation time polynomial in $U,n,\bits(\kappa)$.
\end{lemma}
\begin{proof}
Put $T_0=(U+2)^{2U+8}$. Then
\[
     \frac{T_0^U}{\binom{T_0}U}
        = U!\prod_{i=0}^{U-1}(1-i/T_0)^{-1}.
\]
The product before inversion lies between $1-U^2/(2T_0)$ and $1$, by the product bound $\prod(1-d_i)\ge1-\sum d_i$ for $0\le d_i\le1$. Since $(1-u)^{-1}\le1+2u$ for $0\le u\le1/2$, the displayed ratio belongs to $[U!,U!+1)$ by $U!U^2<T_0$. Thus ordinary floor division yields $U!$. Apply Theorem~\ref{binom} and the power and division procedures.
\end{proof}

\begin{lemma}\label{allprimes}
For $U\ge2$, the product
\[
                           M=\prod_{U<p<2U}p
\]
over primes has a fixed functional realization with intended bit lengths and computation time polynomial in $U,n,\bits(\kappa)$.
\end{lemma}
\begin{proof}
Let $C=\binom{2U}U$ and $F=U!$. Use
\[
                         M=C/\gcd(C,F^{2U}).
\]
Indeed every prime in $(U,2U)$ has valuation one in $C$ and is absent from $F$. There is no prime divisor of $C$ greater than or equal to $2U$, since $2U$ is composite. All prime powers in $C$ with prime at most $U$ divide $F^{2U}$ by $C\le 2^{2U}$ and the divisibility of $F$ by each such prime. The gcd thus removes exactly the unwanted prime powers. Lemma~\ref{factorial} and Theorem~\ref{binom} apply to these arguments.
\end{proof}

Choosing all primes in the interval, rather than merely finding sufficiently many, is essential to the uniqueness argument. No primality test is required in the natural-number equations. For the direction constructing a witness given a computation, the interval has polynomial length in the original input length. Its primes can be listed by trial division.
\section{A fixed number of conditions for many binary positions}\label{rows}

We describe an arithmetic representation of a list of digits. The purpose of using different moduli is to make multiplication and equality act at all positions at once. The difficulty for counting is to give each position a forced label. We give the full construction.

Fix $U\ge2$. Write $\mathcal P=\{p\text{ prime}:U<p<2U\}$ and use the integer $M$ of Lemma~\ref{allprimes}. In all our applications $\mathcal P$ is nonempty. Put
\begin{equation}\label{rowconstants}
      K=4U,\qquad w=16U^2,\qquad k=w^2,\qquad Q=M^{2k}.
\end{equation}
We call an integer in $[0,Q)$ a residue variable. Its entry in row $p$ is its class modulo $p^{2k}$. The Chinese remainder theorem gives a bijection between residue variables and tuples of their row entries. We always choose the least nonnegative residue for the global variable when imposing a congruence modulo $Q$.

\subsection{Small entries and the prime in each row}

\begin{lemma}\label{smallentries}
For a residue variable $T$ the single condition
\begin{equation}\label{residuebinom}
                          \binom TU\equiv0\pmod Q
\end{equation}
is equivalent to having an entry in $\{0,\ldots,U-1\}$ in every row.
\end{lemma}
\begin{proof}
For each $p\in\mathcal P$, the denominator $U!$ is prime to $p$. Among $T,T-1,\ldots,T-U+1$ at most one is divisible by $p$, since the differences between distinct entries are less than $p$. Thus divisibility of the product by $p^{2k}$ forces one factor to be zero modulo $p^{2k}$, and conversely. This argument also covers a genuinely zero factor.
\end{proof}

Impose \eqref{residuebinom} on a variable $T'$ with $T'+U\equiv0\bmod M$. Its entry $i$ at $p$ must have $i+U$ divisible by $p$, with
\[
                         0<i+U<2U<2p .
\]
Therefore $i=p-U$, a valid value. The variable $T'$ is uniquely determined. Let $P$ be the residue of $T'+U$ modulo $Q$. It has entry $p$ in every row $p$. This does not require any polynomial in the equations indexed by $p$.

Given another variable $T$ satisfying \eqref{residuebinom}, let $i_p$ be its small entry at $p$. We need a residue variable $E$ with entries $2^{i_p}$. For $B_{\min}$ as in Section~\ref{binomial} with $T$ replaced by $T+1$, choose $B=1+Q B_{\min}$. When $T>0$ use $W=W_{U,B}(T)$ from Theorem~\ref{binom}. When $T=0$ the required $W$ equals $B^U$. A uniform realization applies the theorem first at $T+\epsilon$ with the bit $\epsilon$ of the zero case as in the proof of that theorem, then uses
\[
                  W=(1-\epsilon)W_{U,B}(T+\epsilon)+\epsilon B^U.
\]
This fixes every auxiliary value in either case.

For $j\le U$, the denominator $j!$ is a unit at every row prime. Thus reduction of $\binom Tj$ in row $p$ gives $\binom{i_p}j$. Since $B\equiv1\bmod Q$, the residue $E$ of $W$ satisfies
\begin{equation}\label{rowexp}
                 E\equiv \sum_{j=0}^U \binom{i_p}{j}
                        =2^{i_p}\pmod {p^{2k}} .
\end{equation}
We have obtained componentwise powers of two with the same fixed number of conditions for every $U$.

\subsection{Adding entries without enumerating the primes}

Multiplication and addition modulo $Q$ act separately on rows. For the later checks we need the ordinary sum across all rows, which is different from either operation. Since $Q$ is odd, there is a unique residue variable $H$ with
\[
                              2H\equiv P^w-1\pmod Q .
\]
For an integer expression $G$ write $\Sigma(G)=\tau$ for the following fixed list of conditions with a residue variable $c$ and a natural variable $Y$:
\begin{align}
         c&\equiv G H^w \pmod Q,&
         YP^k&\equiv c M^k\pmod Q, \label{aggregate}\\
         0&\le Y<M^k,&
        (\tau-1)M^k&<2^wY\le\tau M^k.\label{ceilagg}
\end{align}
Negative terms in \eqref{ceilagg} are moved to the opposite side before introducing nonnegative slacks. In particular $\tau=0$ is permitted.

\begin{lemma}\label{sumrows}
If $G\equiv g_p\bmod p^{2k}$ with $0\le g_p<2^{w/2}$ for every $p\in\mathcal P$, the conditions determine precisely
\[
                           \tau=\sum_{p\in\mathcal P}g_p
\]
and uniquely determine $c,Y$ and the auxiliary variables.
\end{lemma}

\begin{proof}
In row $p$ put
\[
                     c_p=g_p\big((p^w-1)/2\big)^w .
\]
Then $c\equiv c_p$ there. Since $P^k\equiv p^k\bmod p^{2k}$, division by $p^k$ in the second congruence of \eqref{aggregate} gives
\[
                         Y\equiv c_p(M/p)^k\pmod {p^k}.
\]
Conversely these congruences imply the original congruence. Each summand $c_p(M/p)^k$ vanishes modulo $r^k$ at every other prime $r$ of the set. Consequently $Y$ is the residue modulo $M^k$ of the nonnegative integer
\begin{equation}\label{specialsum}
            \sum_p c_p(M/p)^k
                =M^k\,2^{-w}\sum_p g_p(1-p^{-w})^w ,
\end{equation}
where we used $k=w^2$.

There are at most $U$ rows, so $\sum_p g_p<U2^{w/2}<2^w$. Thus \eqref{specialsum} is already in $[0,M^k)$ and equals $Y$. Moreover
\[
  0\le\sum_p g_p-\frac{2^wY}{M^k}
        \le w\sum_p g_p p^{-w}
        < wU 2^{w/2}3^{-w}<1 .
\]
For the last strict inequality use $w=16U^2\ge64$, $U\le\sqrt w$ and $\sqrt 2/3<1/2$. The ceiling of $2^wY/M^k$ is therefore the desired sum, even when it is zero. The interval and quotient conventions determine all choices uniquely.
\end{proof}

As a first use of the lemma, put $N=\Sigma(1)$. The variable $N$ now equals the number of row primes. The integer $w$ was chosen using only $U$, so its determination did not require prior knowledge of $N$.

\subsection{From labels to an ordering}

Impose \eqref{residuebinom} on $T$, construct $E$ by \eqref{rowexp} and require
\begin{equation}\label{bitcount}
                            \Sigma(E)=2^N-1 .
\end{equation}
Lemma~\ref{sumrows} applies since $i_p<U$. The integer on the right has $N$ ones in binary. A sum of $N$ powers of two has at most $N$ ones, and any repetition of an exponent would allow a carry, reducing the number of summands by one. Equality forces all labels distinct. Uniqueness of binary expansion makes the labels precisely $0,\ldots,N-1$.

This still permits $N!$ assignments of labels. To force one, write $p_j$ for the prime with label $j$ and form
\[
               E_K\equiv E^K\pmod Q,\qquad Z_1=\Sigma(P E_K).
\]
The row at $p_j$ contributes $p_j2^{Kj}$. Introduce two more residue variables $D_0,D_1$, both satisfying \eqref{residuebinom}, and write $D=U+1+D_0$ as an ordinary expression. Require
\begin{align}
     Z_2&=\Sigma(D E_K 2^K),\label{Z2}\\
     Z_1&=2^K h+r_0,\qquad 0\le r_0<2^K,\label{lowblock}\\
     Z_2&=Z_1-r_0+2U\cdot 2^{KN},\label{alignblocks}\\
     D_1&\equiv D-P-1\pmod Q .\label{deltaorder}
\end{align}
The values $\nu_j$ of $D$ at $p_j$ are in $[U+1,2U]$. Each summand in the two uses of $\Sigma$ is bounded by $2U\cdot 2^{KU}<2^{w/2}$, because $KU=4U^2$ and $w/2=8U^2$. Thus
\begin{equation}\label{bothZ}
                   Z_1=\sum_{j<N}p_j2^{Kj},\qquad
                   Z_2=\sum_{j<N}\nu_j2^{K(j+1)} .
\end{equation}

\begin{proposition}\label{sorted}
The conditions \eqref{bitcount} and \eqref{Z2}--\eqref{deltaorder} force $p_0<p_1<\cdots<p_{N-1}$. For this assignment all their variables have unique values.
\end{proposition}
\begin{proof}
Since $2U<2^K$, \eqref{bothZ} gives base-$2^K$ expansions with no carries. Thus $r_0=p_0$, and \eqref{alignblocks} gives $\nu_j=p_{j+1}$ for $j<N-1$ and $\nu_{N-1}=2U$. For each $j$ the entry of $D_1$ is in $[0,U-1]$ and by \eqref{deltaorder} is congruent to $\nu_j-p_j-1\in(-U,U)$ modulo $p_j^{2k}>2U$. Hence it equals that difference. In particular $\nu_j>p_j$ for every $j$.

Conversely take increasing order. All the displayed expressions then have the prescribed small entries. In particular the final difference $2U-p_{N-1}-1$ is nonnegative and strictly below $U$. The two $D$ variables are determined by their entries and all uses of \eqref{residuebinom} and $\Sigma$ are functional. The unique residue $T$ corresponds to those ordered labels. This also covers $N=1$ with no adjacent primes to compare.
\end{proof}

\begin{example}
For $U=6$ the rows correspond to $7,11$. Here $K=24$ and the two sums are
\[
        Z_1=7+11\cdot 2^{24},\qquad
        Z_2=11\cdot2^{24}+12\cdot2^{48}.
\]
The differences stored in $D_1$ are $3,0$. Interchanging the labels would require the first difference to be $7-11-1=-5$, impossible with a small nonnegative residue. The same comparison checks all neighbours at once for general $U$.
\end{example}
\section{Functional Boolean operations on long words}\label{words}

Let $a\lo b$ denote bitwise inclusion for nonnegative integers, meaning that each binary one in $a$ occurs also in $b$ at the same position. We allow leading zeros in a word of fixed length. In this section $N$ is the number of rows determined in Section~\ref{rows}.

\subsection{From ordered rows to inclusion}

Use two residue variables $v,v'$ with
\begin{equation}\label{idempotent}
         v^2\equiv v,\qquad (v')^2\equiv v',\qquad vv'\equiv v\pmod Q .
\end{equation}
In the third congruence, $v$ on the right is the first variable. Impose
\begin{equation}\label{includes}
                        \Sigma(v E)=a,\qquad\Sigma(v'E)=b .
\end{equation}

\begin{theorem}\label{incl}
Given the fixed row construction of Section~\ref{rows}, equations \eqref{idempotent}--\eqref{includes} are functional for $a\lo b$ with $0\le a,b<2^N$.
\end{theorem}
\begin{proof}
An idempotent modulo a prime power is $0$ or $1$, since the two consecutive integers in its defining product are coprime. Write $\epsilon_j,\epsilon'_j$ for the entries of the two variables in row $p_j$. The last congruence gives $\epsilon_j\le\epsilon'_j$. By Lemma~\ref{sumrows},
\[
                      a=\sum_{j<N}\epsilon_j2^j,\qquad
                      b=\sum_{j<N}\epsilon'_j2^j.
\]
This gives the requested relation and the length restriction. Conversely the two binary expansions prescribe all entries, hence unique residue variables by the Chinese remainder theorem. The equations hold and all remaining auxiliary values are determined.
\end{proof}

\begin{lemma}\label{bitcost}
For $U$ polynomial in $n$, the entire construction through Theorem~\ref{incl}, including any fixed number of inclusion tests, uses a fixed number of equations with intended bit lengths and computation time polynomial in $n$ and $\bits(\kappa)$. The soundness implications hold under the bit restriction of Lemma~\ref{budget}.
\end{lemma}
\begin{proof}
The number of displayed uses of a condition is fixed. The lists indexed by $p$ and $j$ occur only when interpreting the congruences. In particular \eqref{bothZ} is a consequence of the two fixed lists \eqref{aggregate}--\eqref{ceilagg} and requires no new equations. Note that $K,w,k$ in \eqref{rowconstants} are polynomial in $U$ and that $N\le U$. We have $M\le 2^{2U}$, so $\bits(Q)\le 4kU+1$. Every residue variable has at most this length. Raising it to a polynomially bounded exponent costs only polynomial bit length, and all its powers use Lemma~\ref{naturalpower}.

All top arguments in the binomial coefficient tests have polynomial bit length. In the row-exponent test the bit length of $1+Q B_{\min}$ is polynomial in $U$ since $\bits(T)\le\bits(Q)$. Thus Theorem~\ref{binom} gives polynomial bit bounds for every internal operation. The power and factorial procedures also have these bounds. The integer $Y$ in \eqref{aggregate} is smaller than $M^k$. All other terms in the two equations, including $H^w$ and $P^k$, have polynomial bit length. The lengths depend on $\kappa$ only through the bound of Lemma~\ref{naturalpower} and a fixed number of its compositions.

To compute the intended variables, list the interval primes, sort them, and use the Chinese remainder theorem with the indicated residues, using the Euclidean algorithm. The number of primes and the bit lengths of all moduli are polynomially bounded. The rational approximation procedures of Section~\ref{binomial} construct their witnesses in polynomial time. All exponents on intended inputs have polynomial value. These observations prove the size and computation claim. For correctness, each implication from a list of equations in the common box has been proved imposing only the stated bit restriction and conditions already forced earlier in the proof.
\end{proof}

\subsection{Word operations}

Take $m_0\le N$ and $I=2^{m_0}-1$. For $0\le a,b\le I$ a symbol such as $a\land b$ denotes the integer obtained by applying Boolean conjunction to the two words bit by bit. The complement of $a$ in this length is $I-a$, since subtracting from a word of ones requires no borrow. In particular,
\[
                       a\land b=0\quad\Longleftrightarrow\quad
                       a\lo I-b .
\]
The following conditions impose $u=a\land b$:
\begin{align}
           u&\lo a,\qquad u\lo b,\notag\\
                         a-u&\lo I-(b-u).\label{AND}
\end{align}
The first two inclusions ensure that subtraction simply deletes the chosen bits. The third says no common bit remains. Thus $u$ is forced. Each inclusion is functional by Theorem~\ref{incl}. Complement and conjunction now allow any fixed Boolean formula on a fixed number of words. The word length can change from one use to the next by padding with leading zeros when it remains at most $N$.

For a shift by $j\ge0$ we use multiplication by $2^j$ and enlarge the word length so that no upper bit is lost. To restrict a word to specified positions, use conjunction with a word having ones at those positions. We use only masks given by explicit arithmetic expressions, such as the geometric sum for the first column of a rectangle. No mask is supplied by a separate string input.

\begin{remark}
Although the ordered prime construction can be reused for all word operations in one computation, there is no need to identify their individual digit variables. Each occurrence of an operand with a given value has precisely one digit variable even if repeated. This is different from a proof of word inclusion that lets each use choose an independent permutation of the rows.
\end{remark}

\section{Checking a computation tableau}\label{tableau}

We finish the proof of Theorem~\ref{Nbox}. We specify boundary conditions explicitly because a shift on the word of all cells can otherwise bring the first cell of one row into the neighbourhood of the last cell of another. Tableau encodings originate with the local verification of computations in complexity theory \cite{Cook,Levin}. Here uniqueness of the auxiliary variables in an accepted tableau is also required.

\subsection{Preparation of the machine}

We may take a single semi-infinite tape with a fixed left end, a finite alphabet and a polynomial time bound $t(n)$ given by an integer polynomial. To pass from a fixed number of tapes use a single-tape encoding of their used segments with marks for the heads. A deterministic scan finds the scanned symbols. At one designated step choose the original transition, including its index when different choices have the same action. Then deterministic scans update the segments and return to the designated state. Each original step costs polynomial time. The boundaries of the segments are deterministically maintained. Thus each computation is simulated once and its transition choices can be read back.

Assume the first tape square is a permanent left-end symbol, with the head initially there, and input bits following in order from low to high. An ordinary binary input in the opposite order can be reversed deterministically at the start. We assume halting states have one stationary continuation and any missing transition leads deterministically to rejection. A move left of the end is disallowed by the program of the machine. Neither convention introduces additional accepting branches. With $N$ still denoting the number of rows in the arithmetic construction, we write $\mathcal M$ for the machine to be tested.

Choose
\[
                S=t(n)+n+6,\qquad m_0=S^2,\qquad m_1=2S^2 .
\]
Use a square of $S$ rows and $S$ columns, with both the first and the last column occupied by a special delimiter $\#$. Interior columns are numbered $1,\ldots,S-2$, with column one holding the left-end symbol. No valid head reaches the last delimiter within the time bound, because the head can move at most $t(n)$ times before entering its stationary continuation.

Choose $U$ by a fixed polynomial in $n$ so that the number of primes in $(U,2U)$ is at least $m_1$. Such a choice follows from the prime number theorem. It can be made effective, for example by the explicit bounds for $\pi(X)$ in \cite{RS}. To see the relevant estimate, for sufficiently large $U$ these bounds give
\[
  \pi(2U)-\pi(U)>
          \frac{2U}{\log(2U)}-\frac{1.256\,U}{\log U}
           >\frac{U}{2\log U}.
\]
Here $2U$ is composite. Taking $U=(S+A_0)^4$ with fixed $A_0$ sufficiently large gives the desired inequality at every length. Since $S$ is forced by the certified length, $U$ is uniquely determined. Lemma~\ref{bitcost} applies.

\subsection{Letters and masks}

A letter of a tableau cell is either the delimiter, a tape symbol, or a triple $(a,q,\tau)$ consisting of a tape symbol, a machine state and a legal transition index for that state and symbol. Such triples are head letters. The alphabet $\mathcal A$ is fixed. When the state is halting, the index must be that of the single stationary continuation.

Represent position $(r,i)$ by bit $rS+i$ for $0\le r,i<S$. For each $\sigma\in\mathcal A$ assign a natural number $X_\sigma$ with $m_0$ bits allowing leading zeros. Require pairwise disjointness of these words by Section~\ref{words}, and impose
\[
                   \sum_{\sigma\in\mathcal A}X_\sigma=2^{m_0}-1.
\]
Since no carries occur, every position has exactly one letter. Define
\[
              D_0=\frac{2^{m_0}-1}{2^S-1},\qquad
              X_{\#}=(1+2^{S-1})D_0 .
\]
The quotient is exact by the geometric sum and can be imposed by one multiplication. Thus all rows have precisely the indicated two delimiters.

Write $J=2^S-1$ for the mask of the first row. We describe its contents by conjunctions with $J$. For the symbols $1,0$ respectively the words on this row must be
\[
                              4z,\qquad 4(2^n-1-z).
\]
For the blank the required word is
\[
                         \sum_{i=n+2}^{S-2}2^i=2^{S-1}-2^{n+2}.
\]
Require the sum of the initial-state head letters at the left-end symbol, restricted to this row, to equal $2$. These letters distinguish all allowed first choices. Together with the fixed delimiters these conditions exhaust the row, including for $z=0$, for which $n=1$ and a single zero digit is present.

\subsection{Local transitions}

Let $C$ be the mask of positions in rows $1,\ldots,S-1$ and interior columns $1,\ldots,S-2$. It is given by
\[
                     C=(D_0-1)(2^{S-1}-2).
\]
For every forbidden quadruple of letters $(a,b,c,d)$ impose
\begin{equation}\label{window}
 C\land (2^{S+1}X_a)\land (2^S X_b)
        \land (2^{S-1}X_c)\land X_d=0 .
\end{equation}
The words here have length at most $m_1$ since $S+1\le S^2$. At a tested bit $rS+i$ the three shifted words refer in order to positions $i-1,i,i+1$ in the preceding row. The mask removes all first-row and delimiter positions from these tests.

The forbidden list is the complement of the following local relation on the finite alphabet. Its choice on triples that cannot occur in a legal row is immaterial, and those triples may be declared forbidden with every output. On a legal row apply the transition stored at the head. It specifies the new symbol at the old head and the next state and head movement. At an interior position the old triple determines the updated tape symbol and whether the new head is there. If it is not there the only allowed output letter is the updated tape symbol. If it is there the output must give that symbol and the new state, together with any legal next transition for them. This last freedom is confined to one cell. The delimiter may appear as a neighbour. A left-end symbol is maintained in the ordinary program, and stationary transitions are covered by the same definition.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.7cm,y=1.1cm,font=\small,>=Stealth]
\foreach \i in {0,1,2,3,4}{
\draw[ink] (\i,0) rectangle +(1,1);
\draw[ink] (\i,-1.6) rectangle +(1,1);}
\foreach \i/\name in {1/a,2/b,3/c}{
\fill[tint] (\i+.02,.02) rectangle +(.96,.96);
\node at (\i+.5,.5) {$\name$};
\draw[->,sea] (\i+.5,0) -- (2.5,-.6);}
\node at (2.5,-1.1) {$d$};
\node[anchor=east] at (-.1,.5) {$r-1$};
\node[anchor=east] at (-.1,-1.1) {$r$};
\foreach \i/\name in {1/{i-1},2/i,3/{i+1}}{\node at (\i+.5,1.35) {$\name$};}
\end{tikzpicture}
\caption{A window in the tableau. The shift by $S+1$ carries $a$ to the position of $d$, and the shift by $S-1$ does this for $c$.}\label{windowfig}
\end{figure}

Finally require a nonzero sum of the words for head letters in accepting states, for instance by equating the sum to $1+h$ for a natural number $h$. This tests occurrence without choosing a particular accepting time.

\begin{proposition}\label{paths}
The assignments to the words satisfying these conditions correspond bijectively to accepting computations of $\mathcal M$ on $z$.
\end{proposition}
\begin{proof}
A computation, continued by stationary steps, determines all letters, including one transition choice per head. In the last row the transition is forced since every branch has halted. This gives the words and all tests hold.

Conversely the initial row is legal and has a single head. Suppose a row is legal. Every tested interior position on the next row has exactly the prescribed updated symbol. There is precisely one new head by the stored transition and the boundary conventions. Its legal transition choice is read from its letter. The delimiter columns have already been fixed. Induction gives a computation, which accepts by the final nonzero test. Two computations choosing different transition indices have different head letters even if the resulting tape configurations coincide.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Nbox}]
Use the natural conditions of Section~\ref{naturalstart} for the input length and all arithmetic expressions. Build the row system, digit tests and tableau above. The number of local windows is at most $|\mathcal A|^4$ and is independent of the input. Thus the resulting list is finite and fixed.

Within the bit restriction of Lemma~\ref{budget}, each forced arithmetic step is sound. The length test fixes $n$ and hence $S,U$. The construction through Theorem~\ref{incl} fixes the sorted prime table and all auxiliary variables for each word test. The masks and conjunctions are functional. Proposition~\ref{paths} shows that each accepting computation gives exactly one possible list, and that there are no other lists.

Given an accepting computation, form the intended row entries and words, then compute the unique witnesses of the arithmetic tests. Lemma~\ref{bitcost} and the polynomial bounds on the remaining powers show all lengths are polynomial in $n,\bits(\kappa)$. This is a fixed sequence of polynomial bounds, so it is dominated by one bound of the form in Lemma~\ref{budget}. Apply that lemma and sum the squares of the differences in the final equations. This gives $F,p$ over the original input. All witnesses are computable in polynomial time from the computation. From a witness, read the head letters in each row to recover the computation, including transition indices. Deterministic simulation bookkeeping can be removed by retaining the designated transition steps. This proves both directions of the bijection.
\end{proof}

The proof of Theorem~\ref{main} is now complete. The only nondeterministic preliminary calculation beyond the original machine in the signed construction is the unique check of the four-square data. Its existence does not assert a deterministic procedure for the forward direction in the signed statement.
\section{A single family for a fixed time exponent}\label{uniform}

Theorem~\ref{main} associates a family to a machine. We describe how far one can go with a single choice of the polynomial and the radius. There are two different forms of uniformity. With unrestricted polynomial-time changes of input, a complete count suffices. With an affine change of input, a bound on the time exponent is natural.

\begin{definition}
A dyadic progression is a map $x\mapsto 2^b x+a$ with integers $b\ge1$ and $0\le a<2^b$. Its binary suffix is the $b$-bit encoding of $a$, including leading zeros if necessary.
\end{definition}

\begin{theorem}\label{uniformtheorem}
Fix an integer $c\ge1$. There is one family $G_c$ with one polynomial bit bound $q_c$ satisfying the geometric conclusions of Theorem~\ref{main} such that every machine $M$ with running time $O((n+1)^c)$ on all branches admits a dyadic progression on which
\begin{equation}\label{progression}
            c_{G_c,q_c}(2^b x+a)=\acc_M(x)\qquad (x\in\N).
\end{equation}
The progressions may be chosen pairwise disjoint for distinct machine descriptions. No single fixed polynomial, number of variables and polynomial bit bound realize \emph{all} $\sh$ functions by dyadic progressions.
\end{theorem}

\begin{proof}
Construct a universal machine $U_c$ reading inputs from the low-order end for its initial parsing. A suffix read in that direction has the form
\[
                      1^l\,0\, D\, 0^j\,1 ,
\]
where $D$ has $l\ge1$ bits and describes a machine, and $j\ge0$ is padding. Reject malformed descriptions. This language of prefixes in the reading direction is prefix-free. The high bit of the suffix is $1$, so that the entire suffix is present even when the remaining quotient is zero. After consuming the suffix interpret the remaining digits as $x$, taking $x=0$ when none remain.

With $m$ the total input length, simulate the described machine for at most $(m+1)^{c+1}$ of its own steps. Reject a branch that has not halted within that limit. The simulation has polynomial overhead independent of the description, since the description has length at most $m$. One may scan the transition table and choose an index among the legal moves with a fixed-width binary guess of the index and rejection of unused codes. The resulting simulation gives each accepting computation exactly one accepting transcript.

For a fixed $M$ choose $C\ge1$ so that its branches use at most $C(n+1)^c$ steps at all lengths. Choose enough padding that $b=2l+j+2\ge C+1$. Then $m+1\ge n+1$ and $m+1\ge C$, also at $x=0$. The clock never cuts short a branch of $M$. The common suffix defines the required progression. Prefix-freeness makes the progressions disjoint across different descriptions. Applying Theorem~\ref{main} to $U_c$ proves \eqref{progression}.

For the negative assertion let $q$ have degree $d$ and let the number of coordinates be $h$. The number of points on any fixed progression is bounded by the full box size, hence by
\[
                           2^{h(q(n+b)+1)}
\]
for $x>0$. The function $2^{n^{d+1}}$ belongs to $\sh$ by making $n^{d+1}$ unrestricted binary choices, and eventually exceeds this bound on every fixed progression. This proves the limitation.
\end{proof}

The degree of the bit bound in the last argument matters even though the degree of the equation is always four. The geometric family for a fixed exponent can realize both sparse and dense sets of witnessing inputs. The disjointness assertion concerns the coding of machines and is independent of the geometry of the individual fibres.

\begin{corollary}\label{complete}
There is one smooth family with integral rational geometric fibres as in Theorem~\ref{main} for which counting the points in the stated boxes is $\sh$-complete under parsimonious polynomial-time reductions. Testing whether the box contains any point is $\np$-complete.
\end{corollary}
\begin{proof}
A fixed machine can count the satisfying assignments of a Boolean circuit given in an ordinary explicit encoding. It guesses one bit per designated input and evaluates the circuit deterministically. Its clock has some fixed polynomial exponent. Code the circuit by prefixing a $1$ to its description, and apply Theorem~\ref{uniformtheorem} to the counting machine at that exponent.

For clarity, the reduction to this circuit count preserves multiplicity. For an arbitrary polynomial-time nondeterministic machine and a given input, make a Boolean input list containing one fixed-length transition index for each time through the clock bound. A deterministic computation rejects invalid indices and requires every unused choice after halting to be zero. Simulate this computation by a polynomial-size circuit, for instance by unrolling the successive local updates of Section~\ref{tableau}. The circuit can be constructed in polynomial time from the original input. Each accepting computation gives exactly one satisfying list. This proves hardness and the analogous assertion for existence. Membership follows from Theorem~\ref{main}.
\end{proof}

\subsection{Counting predicates}

The single polynomial in Corollary~\ref{complete} gives a convenient way to represent predicates on tuples of counts. The following equalities concern numerical inputs and use standard conventions for counting classes \cite{Valiant,Fenner}. We spell out the restrictions on the reductions.

\begin{proposition}
Let $f$ be the complete count of Corollary~\ref{complete}. Differences
\[
                            f(\alpha(x))-f(\beta(x))
\]
for polynomial-time numerical maps $\alpha,\beta$ are exactly the functions in $\mathsf{GapP}$. Their zero tests give $\mathsf{C}_{=}\mathsf P$, and their positive tests give $\mathsf{PP}$. The parity of a single $f(\alpha(x))$ gives precisely $\oplus\mathsf P$.
\end{proposition}
\begin{proof}
Use the difference-of-two-counts characterization of $\mathsf{GapP}$ \cite{Fenner}. Each count has a parsimonious reduction to $f$, and composing $f$ with a polynomial-time input map preserves membership in $\sh$. The equality and sign assertions follow from the gap definitions, while the parity assertion follows by reducing a single accepting-path count.
\end{proof}

\subsection{A family with an integral section}

There is also a way to prescribe a count with a guaranteed first solution. Start with a machine having one deterministic accepting branch and a second branch running $M$. This gives count $1+\acc_M(x)$, but may not give a simple formula in $x$ for the first solution. The next observation supplies such a formula and will be useful in the matrix application.

\begin{lemma}\label{flag}
Let $f_i(x,z)$ be a finite family of integral quadrics and $R\ge\max(1,|x|)$. Write $f_i^{\rm hom}$ for homogenization to degree two, and impose
\begin{align}
        s^2=s,\qquad h=sx,\qquad z_j=sz_j\quad\text{for all }j,\label{flagzero}\\
                         f_i^{\rm hom}(s,h,z)=0\quad\text{for all }i .
\end{align}
In the common centred cube of radius $R$ there is one additional point beside the original solutions. It is $(s,h,z)=(0,0,0)$. The points with $s=1$ are in bijection with the bounded solutions of the original system.
\end{lemma}
\begin{proof}
The two idempotents in $\Z$ are $0,1$. At $s=0$ the equations \eqref{flagzero} force the indicated coordinates, and homogeneous quadrics vanish at zero. At $s=1$ they force $h=x$, which lies in the cube, leaving the old equations.
\end{proof}

Applying Section~\ref{geometry} to this system gives a smooth quartic with a polynomial section over $\Z$ meeting the box at every input. The count of points off the section is precisely the original count. Thus even if a global section over the integer input line is supplied, computing the number of additional bounded points can be $\sh$-complete. This conclusion uses the common bound also for the new coordinates. It is independent of the existence of additional sections meeting the box only at some inputs.
\section{A tensor pencil with a supplied minimum}\label{tensor}

We give a second application of the signed quadratic representation, independent of the smoothing argument. Fix a matrix size $d_1\times d_2$. A simple matrix is an outer product of two vectors over the base ring. We use integer entries unless another ring is specified. The rank of a tensor of order three over a ring means the least length of a sum of outer products of three vectors. For background on rank and the relation with matrix spaces over fields see \cite{Land}. Here we will verify the required integral basis statement directly. In particular, linear independence over the rationals alone would not establish an upper bound on the integral tensor rank.

Number rows and columns from zero. For a tensor with third-direction slices $D_1,\ldots,D_r$, write
\[
                       \mathcal W=\sum_{i=1}^r \Z D_i .
\]
We call a matrix in $\mathcal W$ \emph{normalized} if its entry at $(0,0)$ is one. For $R\ge1$ define
\begin{equation}\label{normcount}
 \mathcal P_R(\mathcal W)=
 \left\{Z\in\mathcal W:
 \begin{array}{l}
  Z_{00}=1,\quad Z_{ij}=Z_{i0}Z_{0j}\ \text{for all } i,j,\\
  |Z_{i0}|\le R,\quad |Z_{0j}|\le R\ \text{for all } i,j
 \end{array}\right\}.
\end{equation}
The equalities express exactly that $Z$ is normalized and simple. They arise from the two-by-two minors involving the pivot, and give a unique factorization $Z=XY^{\mathsf T}$ with $X_0=Y_0=1$. Interior entries may have absolute value as large as $R^2$.

\begin{theorem}\label{tensorcount}
For each machine $M$ of Theorem~\ref{main} there is a fixed integral tensor pencil
\[
                          \mathcal T(x)=\mathcal T_0+xE
\]
and a bound $R=R_q(x)$ with the following properties for $x\in\N$.
\begin{enumerate}
\item The tensor $\mathcal T_0$ has entries in $\{0,1\}$, and $E$ is a coordinate tensor supported off $\mathcal T_0$. Every axis-parallel line has at most two nonzero entries. All but one third-direction slice are simple with one or two ones. The exceptional slice has at most three nonzero entries.
\item The $r$ slices are independent and give a split inclusion $\Z^r\to\Z^{d_1\times d_2}$. An integral decomposition of length $r$ is available in polynomial time in $\bits(x)$. It remains optimal after base change to any field.
\item With $\mathcal W(x)$ the slice span, we have
\[
                  |\mathcal P_R(\mathcal W(x))|=1+\acc_M(x).
\]
Requiring one specified entry in the pivot column to equal $1$ selects exactly $\acc_M(x)$ matrices. Every counted matrix occurs as a matrix factor in some optimal integral decomposition of $\mathcal T(x)$.
\end{enumerate}
\end{theorem}

A tensor pencil in which the rank itself can change with the parameter occurs in \cite{Pencil}. We adapt the method of encoding quadratic equations in sparse slices. The initial solution in Lemma~\ref{flag} is what allows a minimum decomposition here to be supplied independently of the computation on $x$.

\subsection{The distinguished slice and the parameter}

Let $E_{ij}$ denote a matrix unit. Reserve pairwise distinct rows $0,a,v,w,c$ and pairwise distinct columns $0,b,u,l,d$. The exceptional slice is
\[
                            D=E_{00}+E_{ab}+xE_{cd}.
\]
All other slices will vanish at these three cells, including at $(c,d)$ when $x=0$. Thus for every matrix $Z$ in the span
\begin{equation}\label{special}
                       Z_{ab}=Z_{00},\qquad Z_{cd}=xZ_{00}.
\end{equation}

First specify a list of linear equations we wish to hold on normalized simple matrices. The construction of the actual slices enforcing this list is deferred to Section~\ref{binaryslices}. The following six equations use disjoint cells:
\begin{equation}\label{pin}
\begin{array}{lll}
 Z_{a0}=Z_{0u},& Z_{v0}=Z_{0b},& Z_{vu}=Z_{w0},\\[2pt]
 Z_{au}=Z_{0l},& Z_{al}=Z_{wl},& Z_{wd}=Z_{wb}.
\end{array}
\end{equation}

\begin{lemma}\label{pinlemma}
On $Z=XY^{\mathsf T}$ with $X_0=Y_0=1$, equations \eqref{special}--\eqref{pin} force
\[
    X_a=X_v=X_w=Y_b=Y_u=Y_l=Y_d=1,\qquad X_c=x .
\]
These values also suffice. The implication holds over any commutative ring with identity.
\end{lemma}
\begin{proof}
From $X_aY_b=1$ both factors are units. The first row of \eqref{pin} gives $Y_u=X_a$, $X_v=Y_b$ and $X_w=X_v Y_u=1$. The fourth equation makes $Y_l=X_a^2$ a unit, and the fifth gives $(X_a-X_w)Y_l=0$, so $X_a=1$. Thus $Y_b=X_v=Y_u=Y_l=1$. The sixth equation fixes $Y_d=1$ and \eqref{special} fixes $X_c=x$. Substitution verifies the converse.
\end{proof}

\subsection{From a quadratic system to disjoint cell lists}

Apply Lemma~\ref{flag} to Theorem~\ref{signedquadratic}. Besides the distinguished variables and indices used in \eqref{pin}, make a list of labels for all ordinary variables in the resulting flagged system, and include a parameter label $i_x$ and a unit label $i_1$. Give each label its own ordinary row and column with that label, imposing
\begin{equation}\label{tie}
                              Z_{i0}=Z_{0i}.
\end{equation}
Impose the two extra equations
\[
                    Z_{i_x b}=Z_{cu},\qquad
                    Z_{i_1 b}=Z_{vb}.
\]
The right sides are $x,1$ on normalized simple matrices by Lemma~\ref{pinlemma}. All these cells are distinct from the reserved cells and the cells in \eqref{pin}.

Each quadratic equation, using the parameter label wherever the input occurs, is a signed sum of constants, linear expressions in one label, and products of two labels, after expansion. Use the unit label for integer constants and repeat signed terms for absolute coefficients larger than one. Even a very large number of occurrences here is fixed independently of the input. Omit identically empty equations.

To prevent reuse of a cell, make a fresh label for each operand occurrence. In a square use two different copies. Each fresh label also gets its own row and column with the tie \eqref{tie}. Connect the initial label to all its copies by a chain of equalities, in any fixed order. In the chain and in the linear terms use the three cells
\begin{equation}\label{threecopies}
                             (i,b),\quad(i,u),\quad(i,l)
\end{equation}
as separate occurrences of the same value. Each copy needs at most two chain occurrences and one linear occurrence. An initial label needs at most one prescription and one chain occurrence. Hence the three cells always suffice. A product of copies labelled $i,j$ uses $(i,j)$, which is distinct from the cells in \eqref{threecopies}. All operands used in products have their own occurrence labels, so product cells do not repeat. The flag entry of interest is the entry in row $i_s$, column zero, for the initial label of $s$.

\begin{proposition}\label{celllists}
The resulting linear equations have coefficients in $\{1,-1\}$ on pairwise disjoint lists of cells. On normalized simple matrices satisfying \eqref{special}, they determine the initial labels and all copy labels precisely by the flagged quadratic system. For each assignment of that system, the pivot row and pivot column on all the listed ordinary and special indices are uniquely prescribed.
\end{proposition}
\begin{proof}
The disjointness follows from the cell allocation. Lemma~\ref{pinlemma}, the two initial prescriptions and the ties identify the ordinary rows and columns with the intended values. The chain equations identify all copies, and a product cell is exactly the product of the two corresponding values. Conversely these assignments fix every ordinary and special row and column value of $X,Y$, and verify all equations.
\end{proof}

\section{Binary simple slices for signed relations}\label{binaryslices}

A signed equation on cells need not have a basis of simple binary matrices for its kernel if one uses just those cells. We enlarge the matrix dimensions by fresh rows and columns. The enlargement is arranged to add no freedom to normalized simple points.

\subsection{Paths of cells}

Call a sequence of distinct cells a path if each two consecutive cells have a common row or a common column. There is no requirement on nonconsecutive cells. For one of the cell lists in Proposition~\ref{celllists}, order its cells arbitrarily and connect each consecutive pair by a path. Use new auxiliary rows and columns for every connection. The following rules give the inserted cells.
\begin{enumerate}
\item If $(i,j),(k,l')$ are the endpoints and $j,l'\ne0$, insert
\[
                       (p,j),\ (p,t),\ (p',t),\ (p',l')
\]
for fresh distinct auxiliary rows $p,p'$ and a fresh column $t$.
\item If both endpoint columns are zero, both endpoint rows are nonzero because the pivot is reserved. Use the transpose of the first construction.
\item If $j\ne0$ and the other endpoint is $(k,0)$, then $k\ne0$. Insert
\[
                             (p,j),\ (p,t),\ (k,t).
\]
Reverse this rule if the endpoint with column zero comes first.
\end{enumerate}
Each inserted cell avoids the pivot row and pivot column, and has an auxiliary index. Consecutive cells share a row or column. To change the parity of the number inserted, place one further cell using a fresh row on the first vertical step in a nonzero column, or use the transposed operation in the second case. The extra cell remains adjacent to both ends of that step. These rules also work if some original cells share rows or columns. All newly inserted cells are distinct because the indices used for different connections are fresh.

Choose the parity at every connection so that alternating signs along the resulting path restrict to the given signs, up to an overall sign. If two successive original signs are equal, the distance between their positions in the path should be even. If they differ it should be odd. The two possible insertion lengths implement these alternatives.

Require for every new row $p$ and column $t$ the zero conditions
\begin{equation}\label{auxzero}
                           Z_{p0}=0,\qquad Z_{0t}=0.
\end{equation}
The listed cells in these conditions are outside all the paths. On a normalized simple matrix each auxiliary row and each auxiliary column vanishes entirely. Thus the single alternating equation on the enlarged path imposes exactly the signed equation on the original list.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.5cm,y=.85cm,>=Stealth,font=\small]
\foreach \x/\col in {0/j,2/t,4/{l'}}{\node at (\x,1.0) {$\col$};}
\foreach \y/\row in {0/i,-1/p,-2/{p'},-3/k}{\node at (-1,\y) {$\row$};}
\draw[ink,thick] (0,0)--(0,-1)--(2,-1)--(2,-2)--(4,-2)--(4,-3);
\foreach \x/\y in {0/0,4/-3}{\filldraw[ink] (\x,\y) circle (2.5pt);}
\foreach \x/\y in {0/-1,2/-1,2/-2,4/-2}{\draw[fill=tint,draw=sea,thick] (\x,\y) circle (3pt);}
\end{tikzpicture}
\caption{One connection when both columns are nonzero. The two dark cells are prescribed. The four inserted cells vanish at normalized simple points. Each segment supplies a binary simple slice.}
\end{figure}

\subsection{A split inclusion over the integers}

For a path of length $m$ in cells, let $e_1,\ldots,e_m$ be its matrix units in order. Use the slices
\[
                         e_1+e_2,\ e_2+e_3,\ \ldots,\ e_{m-1}+e_m.
\]
Every sum is simple since the two cells share an index. These sums form an integral basis of the kernel of the alternating linear form on the path. Indeed, subtract the current first coordinate times $e_1+e_2$, then the current second coordinate times $e_2+e_3$, and continue. The final coordinate vanishes precisely when the alternating relation holds. Each multiplier is forced in this procedure, which works over any commutative ring. If $m=1$ the empty family is a basis of the zero kernel. The inclusion is split by the same sequential coordinate eliminations.

Use all these slices on the disjoint paths, the single slice $D$ and all remaining free cell units. The free cells exclude the paths, the three reserved positions of $D$ and the prescribed zeros \eqref{auxzero}. These choices give a direct sum over disjoint sets of cells. On the three reserved cells the pivot reads off the coefficient of $D$. In particular even that summand is split by a map independent of $x$.

\begin{lemma}\label{sparse}
The assembled slices are a split independent family and have the line and support properties in Theorem~\ref{tensorcount}. They span precisely the matrices satisfying \eqref{special}, \eqref{auxzero} and the alternating path equations.
\end{lemma}
\begin{proof}
The basis description gives all the linear assertions. On a path any cell belongs to at most two of the consecutive pair sums. All other cells occur in at most one slice. Within a pair sum every row and column has at most two nonzero entries, and the reserved positions use distinct rows and distinct columns. Thus the bounds hold in all three directions. The only nonconstant entry is the coefficient $x$ at the reserved position $(c,d)$ of $D$.
\end{proof}

\subsection{Replacing the exceptional slice}

\begin{proof}[Proof of Theorem~\ref{tensorcount}]
By Lemma~\ref{sparse}, Proposition~\ref{celllists} and \eqref{auxzero}, normalized simple points are in bijection with the flagged solutions. A bounded solution gives bounded pivot vectors because the extra values are copies, $0,1$ and $x$. Conversely the pivot bounds include every variable of the flagged system. Lemma~\ref{flag} gives the claimed counts.

Every normalized simple point $Z$ has coefficient one on the exceptional slice because $Z_{00}=1$. If the other slices are $D_2,\ldots,D_r$, the integral expansion is
\[
                              Z=D+\sum_{i=2}^r a_iD_i.
\]
Replacing $D$ by $Z$ in the basis leaves a basis of simple matrices. More explicitly, with $e_i$ the standard vectors of the third space, the decomposition is
\[
               Z\otimes e_1+\sum_{i=2}^r D_i\otimes(e_i-a_i e_1).
\]
Every term is simple in the three spaces. For the additional solution of Lemma~\ref{flag} the pivot vectors are explicitly known independently of the accepting paths. Its coefficients are obtained by the path eliminations above. They have polynomial bit length since the pencil dimensions are fixed and all entries are products of two known pivot coordinates. This supplies the claimed decomposition in polynomial time.

The slice flattening has rank $r$ over every field by the split inclusion. A simple three-tensor contributes rank at most one to this flattening. Thus no field admits a shorter decomposition. The same conclusion over $\Z$ follows by extending scalars to $\Q$.
\end{proof}
\section{Grouped products and the normalized schemes}\label{groups}

For arbitrary matrix spaces the normalized simple points in a tensor product need not be products of normalized points. For example, a product of two full matrix spaces contains the outer product of any grouped vectors, and these vectors need not factor across the two slots. We prove the product assertion for our spaces over general coefficient rings.

\subsection{Rigidity of the factors}

Fix a commutative ring $A$ with identity, a value $x\in A$ and the $A$-span $W$ of the slices of Section~\ref{binaryslices}. Write a normalized point as $\alpha\beta^{\mathsf T}$ with $\alpha_0=\beta_0=1$.

\begin{lemma}\label{rigid}
For any such point of $W$ the two modules
\[
        \{X:X\beta^{\mathsf T}\in W\},\qquad
        \{Y : \alpha Y^{\mathsf T}\in W\}
\]
are respectively $A\alpha$ and $A\beta$. In each case the multiplier is the zeroth coordinate.
\end{lemma}

\begin{proof}
Let $X\beta^{\mathsf T}\in W$, $\lambda=X_0$. By \eqref{auxzero} all auxiliary entries of $X$ vanish, as the auxiliary entries of $\beta$ do already. Therefore every inserted cell vanishes and \eqref{pin} holds in its original form. Using $\beta_u=\beta_b=1$ gives $X_a=X_v=\lambda$, and then $X_w=X_v\beta_u=\lambda$. The reserved position $(c,d)$ gives $X_c\beta_d=x\lambda$, hence $X_c=x\lambda$. Every ordinary tie gives $X_i=\lambda\beta_i=\lambda\alpha_i$. This proves the first assertion without dividing by $\lambda$.

For the other direction let $\mu=Y_0$. Again the auxiliary entries vanish by \eqref{auxzero}. The first two equations in \eqref{pin} give $Y_u=Y_b=\mu$. The fourth gives $Y_l=\alpha_aY_u=\mu$ while the sixth gives $Y_d=Y_b$ since $\alpha_w=1$. Every ordinary tie gives $Y_i=\mu\alpha_i=\mu\beta_i$. The converse follows by linearity in each case.
\end{proof}

\subsection{Factorization}

Take finitely many spaces $W_i$ constructed in this way with possibly different machines and parameters. Embed
\[
                     W=W_1\otimes_A\cdots\otimes_A W_m
\]
in the matrix space with all row indices grouped into one index and all column indices grouped into another. The split inclusions ensure this embedding. Use $\mathbf 0$ for the tuple of pivot indices and $\mathcal P(W)$ for the normalized simple points without a size bound.

\begin{theorem}\label{group}
The map
\[
        \prod_{i=1}^m\mathcal P(W_i)\longrightarrow\mathcal P(W),
       \qquad (Z_1,\ldots,Z_m)\longmapsto Z_1\otimes\cdots\otimes Z_m
\]
is a bijection. The inverse freezes all indices outside one slot at zero. These maps commute with every change of coefficient ring.
\end{theorem}

\begin{proof}
Take $XY^{\mathsf T}$ in the target with $X_{\mathbf0}=Y_{\mathbf0}=1$. Freezing all but the $i$th slot at prescribed row and column indices gives a matrix in $W_i$, since on a pure tensor this operation gives a scalar times the $i$th matrix. Freezing those indices at zero gives a normalized simple matrix $\alpha_i\beta_i^{\mathsf T}$. Its vectors are restrictions of $X,Y$ to the $i$th axes through $\mathbf0$.

Now freeze the row indices outside slot $i$ at any tuple $I$, and all outside columns at zero. The resulting matrix $X_{I,\bullet}\beta_i^{\mathsf T}$ lies in $W_i$, so Lemma~\ref{rigid} gives
\[
                             X_{I,j}=X_{I,0}(\alpha_i)_j .
\]
This is true even when $X_{I,0}$ is zero or a nonunit. Repeating for each slot yields $X=\alpha_1\otimes\cdots\otimes\alpha_m$. Freezing the outside columns instead gives $Y=\beta_1\otimes\cdots\otimes\beta_m$. Conversely the product of normalized simple points belongs to the grouped space and each factor is recovered as stated. All formulas are polynomial operations on coordinates.
\end{proof}

The normalized points form an affine scheme, by imposing the linear equations of the span and the pivot identities of \eqref{normcount}. Applying the proof in the coordinate rings shows the two maps are inverse morphisms of affine schemes. This retains infinitesimal points as well as points over fields.
\begin{corollary}\label{grouprank}
Use the integral pencils of Theorem~\ref{tensorcount} on inputs $x_i$ with respective bounds $R_i$. Require \eqref{normcount} on each one-slot restriction with the indicated bound. The grouped count is
\[
                    \prod_{i=1}^m(1+\acc_{M_i}(x_i)).
\]
Requiring the flag in each slot of a subset $I$ to equal one replaces each factor for $i\in I$ by $\acc_{M_i}(x_i)$. Every counted matrix occurs in an optimal integral decomposition of the grouped three-tensor, whose rank is $\prod_i r_i$ over the integers and over every field.
\end{corollary}
\begin{proof}
Theorem~\ref{group} makes the restrictions and flag tests independent factors of a Cartesian product. For each selected matrix take the basis of simple matrices in Section~\ref{binaryslices}. Tensoring the bases gives an integral basis of grouped simple matrices containing the chosen product. Tensoring the split inclusions gives the matching lower bound from the flattening over every field.
\end{proof}

For a common radius $R$ every grouped pivot entry of a counted point is bounded in magnitude by $R^m$. This last inequality alone does not force the individual tests by the preceding proof. No count of complete tensor decompositions is taken. Even for a single matrix the choice of a full basis containing it can be nonunique.

\section{Further questions}

The proof uses three kinds of information about bounds. First the common bit restriction selects a Pell index instead of an arbitrary index in an arithmetic progression. Second the exponent of the natural box is copied exactly in the equations through $H$. Third the gap between $T$ and the outer radius excludes a negative step. A proof that intended solutions have polynomial bit length would address only the existence of short witnesses.

The construction gives a deterministic polynomial-time map from a signed point to its accepting computation. For the converse direction we used the test of Lemma~\ref{selector} on three nonnegative integers. A four-square representation selectable in deterministic polynomial time on every input would allow deterministic polynomial-time maps in both directions by replacing $\rho$ with that selector. Indeed the preliminary check could then be deterministic, and every other forward operation was given explicitly. A different length certificate might give this strengthening without selecting four squares.

The use of a second recurrence at an argument containing a first recurrence term costs another factor of the index in bit length. The prescribed common radius in Section~\ref{wall} pays this cost uniformly. We have made no attempt to minimize the degree of the bit bound. The volume argument in Theorem~\ref{uniformtheorem} concerns a simultaneous representation and gives no sharp lower bound for an individual language.

Finally, the product chart proves rationality of the geometric affine fibres. Ordinary projective homogenization can create singularities on the hyperplane at infinity. Removing those singularities while preserving the integral equation in an affine chart, the centred box and every point multiplicity would require an additional argument.
\section*{Provenance}
\addcontentsline{toc}{section}{Provenance}
AI systems developed the mathematical arguments and wrote the manuscript under human direction. They also assisted with literature searches and informal checks. No independent expert review or formal verification is claimed. The natural-number construction follows \cite{Box}, the smoothing method adapts \cite{Smooth}, and the sparse slice method adapts \cite{Pencil}.

\phantomsection

\end{document}